\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tikz}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Complete Monotonicity of Weighted Santal\'o Functions},pdfauthor={Adam Guetz},pdfsubject={Revised working draft, December 22, 2026}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem*{theoremA}{Theorem A (proof candidate)}
\newtheorem*{theoremB}{Theorem B (proof candidate)}
\newtheorem*{theoremC}{Theorem C (proof candidate)}
\newtheorem*{theoremD}{Theorem D (proof candidate)}
\newtheorem*{corollaryE}{Corollary E (proof candidate)}

\newenvironment{proofcand}[1][Proof candidate]{\begin{proof}[#1]}{\end{proof}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Lap}{\mathcal{L}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\relint}{\operatorname{relint}}

\title{Complete Monotonicity of Weighted Santal\'o Functions}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID
\href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628};
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process''
for authorship and review status.}}
\date{Revised draft, December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a polytope with facet slacks $s_F$ and adjoint $\alpha_P$, we ask when the
homogenisation of the weighted Santal\'o function
$\alpha_P^{u_0}/\prod_Fs_F^{u_F}$ of Pavlov and Telen is the Laplace transform
of a positive measure on the dual cone. We give the following proof candidates.

On a $d$-cube, $d\ge2$, with opposite facet weights $a_i,b_i>0$, the exact range
among $u_0\ge0$ is
\[
  0\le(d-1)u_0\le\sum_i\min\{a_i,b_i,(a_i+b_i-1)_+\}.
\]
Pure directional derivatives give the test $(d-1)u_0\le\sum_i\min(a_i,b_i)$.
For one asymmetric square the first failing mixed derivative has order eight
at $u_0=5/2$. Its order diverges as $u_0$ decreases to $23/10$ from above.
For the square with all weights and $u_0$ equal to $1/2$, the first failure
has order $94$ and requires four directions. Three suffice at order $125$,
while two always pass. The minimum orders use exact polynomial computations.

On the unit path $u_F=1$, a vertex on $k$ of the $n$ facets, with $n\ge k+2$, rules out
$u_0>1+1/(n-k-1)$. A simple zero of the adjoint in the tube over the interior
forces $u_0$ to be a nonnegative integer. A cube with one corner cut off admits
exactly $u_0=0,1$ on the nonnegative unit path.

For the cone $C$ over a polygon and a Lorentzian quadratic form $q$ with
one positive nappe containing $\overline C$ apart from the apex,
$\Omega_C q^\tau$ is completely monotone exactly when $\tau\le1/2$.
At equality the measure has face layers and an interior density given by
$1/(2\pi)$ times the crease mass of a convex piecewise-affine function on the unit disk.
Consequently every polygon admits $u_0=1/2$ on the unit path, and every
pentagon admits exactly $0\le u_0\le3/2$ among nonnegative exponents.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $P\subset\R^d$ be a full-dimensional convex polytope with $n$ irredundant facets $F$, slacks
$s_F(x)=b_F-\langle a_F,x\rangle$ and canonical function $\Omega_P$. The adjoint $\alpha_P=\Omega_P\prod_Fs_F$ is a
polynomial of degree at most $n-d-1$ \cite{ABL,Polypols}. Pavlov and Telen \cite[(20)]{PavlovTelen} study
\[
  V_u=\frac{\alpha_P^{\,u_0}}{\prod_Fs_F^{\,u_F}},
\]
whose critical points are their generalized Santal\'o points. The family contains the logarithmic barrier
($u_0=0$) and the canonical function ($u_0=1$, all $u_F=1$), whose minimisers are the analytic centre and the
Santal\'o point. On the \emph{unit path} $u_F=1$, $u_0\in[0,1]$, the minimiser moves from one to the other
\cite[Proposition~7.3]{G26b}. This note is a companion to \cite{G26b}, whose Section~7 meets the family in the
Santal\'o geometry of laminar tilings and records the endpoint case of complete monotonicity below
\cite[Remark~7.4]{G26b}.

Both endpoints have a probabilistic meaning. The canonical function $\Omega_C$ of the cone $C$ over $P$ is the
Laplace transform of Lebesgue measure on the dual cone \cite{ABL,Lam}, and the homogeneous facet factor
$\ell_F^{-a}$ with $a>0$ is the Laplace transform of the measure with density $r^{a-1}/\Gamma(a)$, $r>0$, on the ray of
the facet covector. So at $u_0\in\{0,1\}$, with $u_F\ge u_0$, the homogenisation of $V_u$ is the Laplace
transform of a positive measure on the dual cone: it is \emph{completely monotone} (CM) on the cone
\cite{MazzucchelliRaman}. Its minimiser is then a moment-matching point of the exponential family that measure
generates. This note asks for which exponents this survives.

\paragraph{Results.} All of them are proof candidates.
\begin{itemize}[leftmargin=2em]
\item \emph{Cubes} (Theorem~A). For $P=[-1,1]^d$, $d\ge2$, all face exponents $u>0$ and $0\le u_0\le u$, the
homogenisation of $V_u$ is CM iff $u_0=0$, or $u>\tfrac12$ and $(d-1)u_0\le d(2u-1)$. The same holds for every
polytope projectively equivalent to a cube, in particular for every quadrilateral. So $\Omega_C^\beta$ is CM on a cube
exactly for $\beta=0$ and $\beta\ge d/(d+1)$. The proof rests on an explicit one-variable kernel
(Lemma~\ref{lem:onefactor}). With unit face exponents and $u_0\ge0$, the unit path is CM exactly for
$u_0\in[0,d/(d-1)]$
(Proposition~\ref{prop:cubepath}); for a quadrilateral that is $[0,2]$.
\item \emph{Unequal weights and derivative tests}
(Theorem~\ref{thm:opposite}, Proposition~\ref{prop:gap} and Theorem~\ref{thm:orders}).
With weights $a_i,b_i$ the pair contributes $\min\{a_i,b_i,(a_i+b_i-1)_+\}$
to the upper bound on $(d-1)u_0$. The proof compares spatial
projections at two times. The vertex bound can exceed the threshold by $d/2$.
Even all pure directional derivatives together give exactly the vertex bound.
We study the first mixed derivatives that separate the two conditions.
\item \emph{Vertex rays} (Proposition~\ref{prop:vertex}). In any dimension, along a vertex lying on $k$ facets the
unit path grows like $\lambda^{(n-k-1)u_0-(n-k)}$, so when $n\ge k+2$ it is not CM for
$u_0>1+1/(n-k-1)$.
\item \emph{Zeros in the tube} (Theorem~B). If $\alpha_P$ has a zero $\zeta$ with $\operatorname{Re}\zeta\in\interior P$
and $d\alpha_P(\zeta)\ne0$, then for every $u_0$ that is not a nonnegative integer, no positive measure represents
$V_u$ on $\interior P$ as a Laplace transform, so its homogenisation is not CM. The cube with one corner cut off,
$[-1,1]^3\cap\{x_1+x_2+x_3\le\tfrac52\}$, has such a zero, so its unit path is CM only at $u_0=0$ and $u_0=1$.
Such a zero makes the homogeneous adjoint non-hyperbolic with respect to the interior direction
$(1,\operatorname{Re}\zeta)$, so it never occurs for a polygon.
\item \emph{A crease measure} (Theorem~C). For every convex polygon $P$ and every ternary quadratic form $q$ of
signature $(1,2)$ with one positive nappe containing the closed cone over $P$ apart from its apex, the function
$\Omega_Cq^{1/2}$ is CM. Its representing measure is a layer $q(v)^{1/2}\delta$ on the face of the dual cone dual to
each vertex $v$, plus an explicit density inside: at $\eta$, $1/(2\pi)$ times the crease mass in the unit disk of a
convex piecewise-affine function $H_\eta$, each crease weighted by its length and the jump of the gradient. For
$0<\tau<\tfrac12$, $\Omega_Cq^\tau$ is CM too, with an explicit density and no face layers
(Proposition~\ref{prop:below}).
\item \emph{An obstruction at the vertices} (Theorem~D). Along a vertex ray, $V_u$ on the unit path of an $n$-gon grows
like $\lambda^{(n-3)(u_0-1)-1}$ and $\Omega_Cq^\tau$ grows like $\lambda^{2\tau-1}$. So the first is not CM for
$u_0>1+1/(n-3)$ ($n\ge4$) and the second not for $\tau>\tfrac12$.
\item \emph{Polygons} (Corollary~E and Proposition~\ref{prop:half}). Every convex polygon is CM on the unit path at
$u_0=\tfrac12$, by the Helton--Vinnikov theorem. Every convex pentagon is CM for every $u_0\in[0,\tfrac32]$ and at no
$u_0>\tfrac32$. A polygon whose adjoint is a Lorentzian quadratic form times linear forms, such as the regular hexagon,
is CM on $[0,1]$. For every polygon and every $q$ as above, $\Omega_Cq^\tau$ is CM iff $\tau\le\tfrac12$.
\end{itemize}

The cut cube shows that the unit path can fail on all of $(0,1)$ in dimension $3$. In the plane, every pentagon passes
on $[0,1]$. That uses the exponent $u_0=\tfrac32$, beyond the path. With $\alpha$ the
homogenised adjoint, a quadratic form of signature $(1,2)$ for a pentagon, $V_{3/2}=\Omega_C\alpha^{1/2}$ is the case
$q=\alpha$ of Theorem~C, and multiplying by the completely monotone powers $\alpha^{u_0-3/2}$, $u_0\in[0,1]$, brings
it back to the path. Between $1$ and $\tfrac32$, $V_{u_0}=\Omega_C\alpha^{u_0-1}$ is the case $q=\alpha$,
$\tau=u_0-1$, of Proposition~\ref{prop:below}.

\paragraph{Related work.} The link between complete monotonicity and positive geometry is developed by Mazzucchelli
and Raman \cite{MazzucchelliRaman}, and motivated from scattering amplitudes by Henn and Raman \cite{HennRaman}.
Theorem~3.18 of \cite{MazzucchelliRaman}, a numerator operator applied to the Riesz distribution of a hyperbolic
denominator, is the framework in which Theorem~C is phrased. Their Theorem~4.5, that every hyperbolic polycon bounded by lines and
one conic is CM, is the closest result we know; it concerns a canonical function, with the conic to the power $-1$.
For negative powers of hyperbolic polynomials, without numerators, complete monotonicity was studied by Scott and
Sokal \cite{ScottSokal}, Kozhasov, Micha\l ek and Sturmfels \cite{KMS} and Wei \cite{Wei}. The Lorentzian case, the
Wallach set $\{0\}\cup[\tfrac12,\infty)$ in three variables, is \cite[Theorem~1.9]{ScottSokal}, and Wei's gap
theorem shows that a hyperbolic polynomial of degree $m$ with a pointed cone and a nonlinear real irreducible factor
has no CM negative power with exponent in $(0,1/(2(m-1)))$ \cite[Theorem~1.2]{Wei}. Riesz distributions of
hyperbolic polynomials, defined for every complex exponent, go back to G\aa rding \cite{Garding}. Section~\ref{sec:scope} lists what we take from these sources and what
we did not find in them.

\section{Setting}\label{sec:setting}

Put $y=(t,x)\in\R\times\R^d$ and let $C=\{(t,x):t>0,\ x/t\in\interior P\}$ be the open cone over $P$, with closed dual
cone $C^*=\{\eta:\langle\eta,y\rangle\ge0\ \forall y\in C\}$. The facet forms $\ell_F(t,x)=b_Ft-\langle a_F,x\rangle$
cut out $C$. We normalise the canonical function of $C$ as
\[
  \Omega_C(y)=\int_{C^*}e^{-\langle\eta,y\rangle}\,d\eta ,
\]
which on the chart $t=1$ is $\Omega_P(x)=d!\,\mathrm{vol}((P-x)^\circ)$ \cite[Section~7.4.1]{ABL},
\cite[Theorem~3]{Lam}, and set $\alpha_C=\Omega_C\prod_F\ell_F$. This is a homogeneous polynomial of degree $n-d-1$
whose restriction to $t=1$ is a positive multiple of $\alpha_P$. On $C$ put
\[
  V_u=\frac{\alpha_C^{\,u_0}}{\prod_F\ell_F^{\,u_F}},
\]
the homogenisation of the function of the introduction. On the unit path we write $V_{u_0}=\alpha_C^{u_0}/\prod_F\ell_F
=\Omega_C\,\alpha_C^{u_0-1}$.

A smooth $f$ on $C$ is \emph{completely monotone} if $(-1)^kD_{w_1}\cdots D_{w_k}f\ge0$ on $C$ for all $k\ge0$ and
$w_1,\dots,w_k\in C$. By the Bernstein--Hausdorff--Widder--Choquet theorem this holds iff
$f(y)=\int_{C^*}e^{-\langle\eta,y\rangle}d\mu(\eta)$ for a positive measure $\mu$ \cite[Theorem~2.2]{ScottSokal},
\cite{MazzucchelliRaman}, which is then unique. Products of CM functions are CM. By continuity,
$D_wf\le0$ also for $w\in\overline C$, so $\lambda\mapsto f(y+\lambda w)$ is nonincreasing for $y\in C$ and
$w\in\overline C$. We write $\Lap[\mu](y)=\int e^{-\langle\eta,y\rangle}d\mu(\eta)$.

\begin{proposition}[the endpoints]\label{prop:endpoints}
If $u_0\in\{0,1\}$ and $u_F\ge u_0$ for every $F$, then $V_u$ is CM on $C$.
\end{proposition}

\begin{proofcand}
For $a>0$, $\ell_F^{-a}=\Gamma(a)^{-1}\int_0^\infty r^{a-1}e^{-r\ell_F}dr$ is the transform of a measure on the ray of
the covector of $\ell_F$, which lies in $C^*$. At $u_0=0$, $V_u=\prod_F\ell_F^{-u_F}$, and at $u_0=1$,
$V_u=\Omega_C\prod_F\ell_F^{-(u_F-1)}$, both products of CM functions. This is \cite[Remark~7.4]{G26b}.
\end{proofcand}

\begin{lemma}[linear images]\label{lem:linear}
Let $L$ be a linear isomorphism of $\R^{d+1}$ with $L(C')=C$ for the cone $C'$ over another polytope $P'$. Then $L$
carries the facet forms of $C$ to positive multiples of those of $C'$, $\Omega_C\circ L=|\det L|^{-1}\Omega_{C'}$, and
$V_u\circ L$ is a positive multiple of the function $V_u$ of $C'$. A function $f$ is CM on $C$ iff $f\circ L$ is CM on
$C'$.
\end{lemma}

\begin{proofcand}
Substitute $\eta=L^{-T}\eta'$ in the integral for $\Omega_C(Ly)$; facet forms pull back to forms vanishing on the facets
of $C'$ and positive on $C'$; and $D_w(f\circ L)=(D_{Lw}f)\circ L$ with $Lw\in C$ for $w\in C'$.
\end{proofcand}

\begin{proposition}[vertex rays]\label{prop:vertex}
Let $v$ be a vertex of $P$, viewed as a vector on an extreme ray of $\overline C$, and put
$e(v)=\sum_{F\not\ni v}(u_0-u_F)-u_0$, the sum over the facets not containing $v$. For every $y\in C$,
$V_u(y+\lambda v)\sim c(y)\,\lambda^{e(v)}$ as $\lambda\to\infty$, with $c(y)>0$. So $V_u$ is not CM if $e(v)>0$ for
some vertex. On the unit path, at a vertex lying on $k$ facets, $e(v)=(n-k-1)u_0-(n-k)$; so if $n\ge k+2$, the unit
path is not CM for any $u_0>1+1/(n-k-1)$.
\end{proposition}

\begin{proofcand}
Since $\alpha_C=\Omega_C\prod_F\ell_F$, $V_u=\Omega_C^{u_0}\prod_F\ell_F^{u_0-u_F}$ on $C$. A facet form vanishing at
$v$ is constant along $v$, and the others satisfy $\ell_F(y+\lambda v)\sim\lambda\ell_F(v)$ with $\ell_F(v)>0$. It
remains to show that $\lambda\,\Omega_C(y+\lambda v)$ has a positive limit. Write $\eta=w+a\,v/|v|^2$ with $w\perp v$
and $a=\langle\eta,v\rangle$, which is $\ge0$ on $C^*$. Then
$\lambda\,\Omega_C(y+\lambda v)=|v|^{-1}\int_0^\infty\lambda e^{-\lambda a}G(a)\,da$ with
$G(a)=\int_{v^\perp}1_{C^*}(w+av/|v|^2)\,e^{-\langle w+av/|v|^2,y\rangle}\,dw$. Since $\langle\eta,y\rangle\ge c_y|\eta|$
on $C^*$, $G$ is bounded, and by dominated convergence it is continuous at $0$, where
$G(0)=\int_\Phi e^{-\langle w,y\rangle}dw$ over the face $\Phi=C^*\cap v^\perp$. This face is a facet of $C^*$, because
$v$ spans an extreme ray of $\overline C$, so $G(0)>0$ and $\lambda\,\Omega_C(y+\lambda v)\to|v|^{-1}G(0)$. A CM
function is nonincreasing along $v\in\overline C$, and the last sentence is the case $u_F=1$.
\end{proofcand}

\section{Cubes}\label{sec:cubes}

The kernel below treats equal weights. Section~\ref{sec:opposite} handles unequal weights, and
Sections~\ref{sec:gap}--\ref{sec:witnesses} ask which derivatives detect failure.

\begin{lemma}[a one-variable kernel]\label{lem:onefactor}
Let $u>0$, $0\le\gamma<u$ and $c=u-\gamma$, and for $A>1$ put
\[
  w(A)=\frac{2^{2u-1}\Gamma(u)}{\Gamma(c)}\,(A-1)^{c-1}(A+1)^{-u}\,
  {}_2F_1\Big(2u-1-\gamma,\,u;\,c;\,\frac{A-1}{A+1}\Big).
\]
Then $t^\gamma\int_1^\infty e^{-tA}(A^2-1)^{u-1}\,dA=\int_1^\infty e^{-tA}w(A)\,dA$ for every $t>0$. If $\gamma\le2u-1$
then $w>0$; if $\gamma>0$ and $\gamma>2u-1$, then $w(A)<0$ for all large $A$.
\end{lemma}

\begin{proofcand}
Put $g(s)=(s(2+s))^{u-1}$, so that $g(A-1)=(A^2-1)^{u-1}$, and let $m=\lceil\gamma\rceil$ and $\beta=m-\gamma\in[0,1)$.
The Riemann--Liouville integral $h(s)=\Gamma(\beta)^{-1}\int_0^s(s-r)^{\beta-1}g(r)\,dr$ (with $h=g$ if $\beta=0$) has
Laplace transform $t^{-\beta}$ times that of $g$. Substituting $r=s\tau$ and using Euler's integral \cite[(15.6.1)]{DLMF},
\[
  h(s)=\frac{2^{u-1}\Gamma(u)}{\Gamma(u+\beta)}\,s^{u+\beta-1}\,{}_2F_1\big(1-u,u;u+\beta;-s/2\big),
\]
which also holds at $\beta=0$. Differentiating the series termwise for $0<s<2$ \cite[(15.5.4)]{DLMF}, and then by
analyticity on $s>0$,
\[
  h^{(j)}(s)=\frac{2^{u-1}\Gamma(u)}{\Gamma(u+\beta-j)}\,s^{u+\beta-1-j}\,{}_2F_1\big(1-u,u;u+\beta-j;-s/2\big),
  \qquad j\le m.
\]
For $j<m$ the exponent $u+\beta-1-j$ is at least $c>0$, so $h^{(j)}(0^+)=0$, and each $h^{(j)}$ grows at most
polynomially. So $m$ integrations by parts give the transform of $h^{(m)}$ as $t^m$ times that of $h$, that is,
$t^\gamma$ times that of $g$. Pfaff's transformation ${}_2F_1(a,b;c;z)=(1-z)^{-b}{}_2F_1(c-a,b;c;z/(z-1))$
\cite[(15.8.1)]{DLMF}, with $c-a=2u-1-\gamma$, gives $h^{(m)}(A-1)=w(A)$, and multiplying both transforms by $e^{-t}$
moves them to $A>1$. At $\gamma=0$ the formula reduces to $w(A)=(A^2-1)^{u-1}$, positive for every $u>0$, which is why
the second sign statement needs $\gamma>0$.

If $\gamma\le2u-1$, every parameter of the ${}_2F_1$ in $w$ is nonnegative and its argument lies in $[0,1)$, so it is
at least $1$. If $\gamma>0$ and $\gamma>2u-1$, then $u<1$, $0<\gamma<1$ and $2u-1-\gamma\in(-1,0)$. By Gauss's formula
and its limiting forms at $1$ \cite[(15.4.20), (15.4.21), (15.4.23)]{DLMF}, the ${}_2F_1$ then tends to $-\infty$ as
$A\to\infty$ when $u>1/2$, since the coefficient $\Gamma(c)\Gamma(2u-1)/(\Gamma(2u-1-\gamma)\Gamma(u))$ of
$(1-z)^{1-2u}$ is negative, and also when $u=1/2$, where a logarithm replaces the power. When $u<1/2$ it tends to
$\Gamma(c)\Gamma(1-2u)/(\Gamma(1-u)\Gamma(-\gamma))<0$.
\end{proofcand}

\begin{theoremA}\label{thm:cube}
Let $P=[-1,1]^d$ with $d\ge2$, all face exponents equal to $u>0$, and $0\le u_0\le u$. Then $V_u$ is CM on $C$ iff
$u_0=0$, or $u>1/2$ and $(d-1)u_0\le d(2u-1)$. The same holds for every polytope projectively equivalent to
$[-1,1]^d$, in particular for every quadrilateral. So $\Omega_C^\beta$ is CM exactly for $\beta=0$ and
$\beta\ge d/(d+1)$, and with unit face exponents $V_u$ is CM for every $u_0\in[0,1]$.
\end{theoremA}

\begin{proofcand}
The facet forms are $t\mp x_i$ and the adjoint is a constant multiple of $t^{d-1}$, so up to a positive constant
$V(t,x)=t^{(d-1)u_0}\prod_i(t^2-x_i^2)^{-u}$. In the coordinates $t\mp x$, the function $(t^2-x^2)^{-u}$ is a product
of two gamma transforms, so it is the Laplace transform of $k(A,p)=2^{1-2u}\Gamma(u)^{-2}(A^2-p^2)^{u-1}$ on $A>|p|$,
paired with $(t,x)$ as $tA+xp$. Put $\hat H(t;p)=\int_{|p|}^\infty e^{-tA}k(A,p)\,dA$. Then
$V(t,x)=\int e^{-\langle p,x\rangle}F(t;p)\,dp$ with $F(t;p)=t^{(d-1)u_0}\prod_i\hat H(t;p_i)$.

\emph{Sufficiency.} For $u_0=0$, $V$ is a product of Laplace transforms. Otherwise give each factor $t^\gamma$ with
$\gamma=(d-1)u_0/d$; as $u_0\le u$, $c=u-\gamma\ge u/d>0$. For $p\ne0$, Lemma~\ref{lem:onefactor} and the scaling
$A\mapsto|p|A$ show that $t^\gamma\hat H(t;p)$ is the transform of $2^{1-2u}\Gamma(u)^{-2}|p|^{2u-2-\gamma}w(A/|p|)$ on
$A>|p|$, which is positive when $\gamma\le2u-1$, the stated condition. So for almost every $p\in\R^d$, $F(t;p)$ is the
transform of a convolution in $A$ of $d$ positive functions, carried by $A\ge\sum_i|p_i|$, and $V$ is the Laplace
transform of a positive function on the dual cone.

\emph{Necessity.} Let $u_0>0$ and suppose the condition fails. As $t\to0$, $\hat H(t;p)$ is asymptotic to a positive
multiple of $t^{1-2u}$ if $u>1/2$ and of $\log(1/t)$ if $u=1/2$, and it tends to a positive limit if $u<1/2$. So for $p$
without zero coordinates, $F(t;p)$ is asymptotic to a positive multiple of $t^{(d-1)u_0-d(2u-1)}$, of
$t^{(d-1)u_0}\log(1/t)^d$ or of $t^{(d-1)u_0}$, and in each case $F(t;p)\to0$ while $F>0$. If $V$ were CM, it would be
the Laplace transform of a positive measure $\mu$ on the dual cone. By uniqueness of the two-sided Laplace transform on
$\{|x_i|<t\}$, $F(t;\cdot)$ would be the density of the image of $e^{-tA}\mu$ under $(A,p)\mapsto p$. These measures
decrease as $t$ grows, and $F$ is continuous in $p$ off the coordinate hyperplanes, so $F(t;p)$ could not increase in
$t$.

The projective images follow from Lemma~\ref{lem:linear}. The last sentence of the statement is the cases
$u_0=u=\beta$ and $u=1$.
\end{proofcand}

\begin{proposition}[beyond $u_0\le u$]\label{prop:cubepath}
Let $P=[-1,1]^d$ with $d\ge2$ and all face exponents equal to $u>0$.
\begin{enumerate}[label=(\alph*)]
\item Let $u_0>0$. If $u>\tfrac12$, $(d-1)u_0\le d(2u-1)$ and $(d-1)u_0<du$, then $V_u$ is CM. If
$(d-1)u_0>d(2u-1)$ or $(d-1)u_0>du$, it is not.
\item If $u=1$, then $V_u$ is CM for every $u_0\in[0,d/(d-1)]$ and for no $u_0>d/(d-1)$.
\end{enumerate}
Both parts hold for every polytope projectively equivalent to $[-1,1]^d$. In particular the unit path of every
quadrilateral, among $u_0\ge0$, is CM exactly for $u_0\in[0,2]$, the bound of Theorem~D(a) at $n=4$.
\end{proposition}

\begin{proofcand}
(a) The sufficiency part of the proof of Theorem~A uses $u_0\le u$ only to make $c=u-\gamma$ positive, with
$\gamma=(d-1)u_0/d$, and $c>0$ is the condition $(d-1)u_0<du$. The necessity part does not use $u_0\le u$. If
$(d-1)u_0>du$, apply Proposition~\ref{prop:vertex} at a vertex of the cube. It lies on $d$ facets, so
$e(v)=d(u_0-u)-u_0=(d-1)u_0-du>0$.

(b) At $u=1$, $d(2u-1)=du=d$, so (a) covers every $u_0>0$ except $u_0=d/(d-1)$, where $\gamma=1$, and $u_0=0$ is
Proposition~\ref{prop:endpoints}. With $u=1$, $k(A,p)=\tfrac12$ on $A>|p|$, so $t\hat H(t;p)=\tfrac12e^{-t|p|}$ is the
transform of $\tfrac12\delta(A-|p|)$. Then $F(t;p)=\prod_it\hat H(t;p_i)$ is the transform of
$2^{-d}\delta(A-\sum_i|p_i|)$, and as in the proof of Theorem~A, $V$ is the Laplace transform of a positive measure,
here carried by the boundary of the dual cone.

The projective images follow from Lemma~\ref{lem:linear}, and a quadrilateral is the case $d=2$.
\end{proofcand}

\subsection{Unequal weights on opposite facets}\label{sec:opposite}

The comparison of spatial projections in Theorem~A has a stronger form.
Removing the least possible time coordinate $A$ at each spatial frequency
lets us see the two facet weights separately. They need not be equal.
On $C=\{(t,x):t>\|x\|_\infty\}$ write
\begin{equation}\label{eq:weighted}
  F_s(t,x)=t^s\prod_{i=1}^d(t+x_i)^{-a_i}(t-x_i)^{-b_i},
  \qquad a_i,b_i>0,\quad s\ge0.
\end{equation}
For the cube $s=(d-1)u_0$ and $F_s$ agrees with $V_u$ up to a positive constant.
We allow $s$ to be free also for $d=1$, where the adjoint alone would give $s=0$.
Write $r_+=\max(r,0)$.

\begin{theorem}[opposite facet pairs]\label{thm:opposite}
For $d\ge1$, the function in \eqref{eq:weighted} is CM precisely for
\[
  0\le s\le K,\qquad
  K=\sum_{i=1}^d\kappa(a_i,b_i),\qquad
  \kappa(a,b)=\min\{a,b,(a+b-1)_+\}.
\]
\end{theorem}

For equal weights $K$ is $0$ for $u\le1/2$, $d(2u-1)$ for $1/2<u\le1$
and $du$ for $u>1$. In the last case the missing endpoint in
Proposition~\ref{prop:cubepath}(a) follows already by taking $s\uparrow du$.
Each fixed mixed derivative at an interior point is continuous in $s$.
The construction below gives a measure there as well.

For $d\ge2$ and $s=(d-1)u_0$, Lemma~\ref{lem:linear} carries the theorem to every
polytope projectively equivalent to a cube, with $a_i,b_i$ the weights on the images
of opposite facets. In particular it covers every quadrilateral with arbitrary
positive weights. If these are $a_1,b_1$ and $a_2,b_2$ on the two pairs of opposite
sides, then among $u_0\ge0$ the function $V_u$ is CM exactly for
$u_0\le\kappa(a_1,b_1)+\kappa(a_2,b_2)$.

\begin{proofcand}
Let $L(p)=\sum_i|p_i|$, so $C^*=\{(A,p):A\ge L(p)\}$. We first fix the
spatial frequency of one pair and study the excess $A-|p|$. Then we compare
two time slices of a putative measure, choosing a different limiting frequency
in each coordinate if necessary.

\smallskip\noindent\emph{One pair.}
In the gamma integral for $(t+x)^{-a}(t-x)^{-b}$ put $A=U+W$, $p=U-W$,
where $U,W>0$ multiply $t+x,t-x$, respectively. Then $dU\,dW=dA\,dp/2$.
For $p>0$, writing $q=|p|$ and $r=A-q$, we have $2U=r+2q$ and $2W=r$.
The projection onto $p$ after multiplication by $e^{-tA}$ has density
\begin{equation}\label{eq:bilateral}
  C_{ab}e^{-tq}H_{ab}(t,q),\qquad
  C_{ab}=\frac{2^{1-a-b}}{\Gamma(a)\Gamma(b)},\qquad
  H_{ab}(t,q)=\int_0^\infty e^{-tr}r^{b-1}(r+2q)^{a-1}\,dr .
\end{equation}
For $p<0$ exchange $a,b$ in $H$. Put $h=a+b-1$. At $q=0$ the integral is
$\Gamma(h)t^{-h}$ for $h>0$ and infinite otherwise. The projection is absolutely
continuous and has mass $t^{-a-b}$. Its value as a density at zero is immaterial.

\smallskip\noindent\emph{A positive measure at equality.}
Use the ordering for the chosen sign of $p$. Write $\kappa=\kappa(a,b)$.
For each $q>0$ we represent $t^\kappa H_{ab}(t,q)$ by a positive measure on
$[0,\infty)$ in the excess variable. If $h\le0$ use \eqref{eq:bilateral}
itself. If $h>0$, set $z=tr$ and $c=z/(2q)$. The transform becomes
\[
  (2q)^{a-1}\int_0^\infty e^{-z}z^{b-1}B(t,c)\,dz,\qquad
  B(t,c)=
  \begin{cases}
  t^{-(h-\kappa)}(t+c)^{-(1-a)},& a\le1,\\
  t^{-(b-\kappa)}(1+c/t)^{a-1},& a>1 .
  \end{cases}
\]
Indeed both expressions for $B$ equal $t^{\kappa-b}(1+c/t)^{a-1}$.
Here $h-\kappa,b-\kappa\ge0$. For $\lambda>0$ put
$G_\lambda(dr)=r^{\lambda-1}dr/\Gamma(\lambda)$ on $r>0$ and put $G_0=\delta_0$.
Then $e^{-yr}G_\lambda$ has transform $(t+y)^{-\lambda}$ for $y\ge0$.
When $a>1$, choose $m=\lceil a-1\rceil$ and $\theta=(a-1)/m$. Integrating
in $y$ gives
\[
 (1+c/t)^\theta=1+\theta\,t^{-\theta}\int_0^c(t+y)^{-(1-\theta)}\,dy .
\]
The $m$th power is the transform of the $m$-fold convolution of
$\delta_0+\theta\int_0^c G_\theta*(e^{-yr}G_{1-\theta})\,dy$.
This includes $\theta=1$. The excess atom at zero before multiplication by
$C_{ab}$ has mass $(2q)^{a-1}\Gamma(b)$ if $\kappa=b$, and zero otherwise.
In fact $\kappa=b$ forces $a\ge1$, and every positive gamma shape removes the atom.

These are Borel measure kernels for $p\ne0$, by integration of nonnegative
Borel functions and pushforward under addition. The varying upper limit
uses the indicator of $0<y<c$. Multiply by $C_{ab}\,dp$ and send $(r,p)$
to $(q+r,p)$. Tonelli's theorem gives the transform
$t^\kappa(t+x)^{-a}(t-x)^{-b}$ in the original order of the weights.
Take products over the pairs and add the time coordinates. The support
satisfies $A\ge L(p)$, with equality exactly when all excesses vanish. For $s<K$,
convolve in time with $G_{K-s}$, which removes all boundary mass. The resulting
transform equals $F_s$ throughout $C$. Finiteness at $(1,0)$ implies local
finiteness of the measure.

The table collects the regimes for $a\le b$. The third column gives one
choice of limit attaining the sharp comparison below. The last column gives
the signs of $p$ for which the one-pair endpoint has an atom at zero excess.
Exchanging $a,b$ reflects $p$.
\begin{center}
\begin{tabular}{lccc}
\toprule
Weights & $\kappa$ & Limit of $p$ & Atom at $A=|p|$\\
\midrule
$a+b\le1$           & $0$     & $0^+$     & Neither sign\\
$a+b>1,\ b<1$       & $a+b-1$ & $0^+$     & Neither sign\\
$a<b,\ b\ge1$       & $a$     & $-\infty$ & $p<0$\\
$1\le a=b$          & $a$     & $+\infty$ & Both signs\\
\bottomrule
\end{tabular}
\end{center}

\smallskip\noindent\emph{Comparison at two times.}
Conversely let $\mu$ on $C^*$ represent $F_s$. For each $t>0$ the projection
$\nu_t(dp)=\int e^{-tA}\mu(dA,dp)$ is finite. Its bilateral Laplace transform
for $\|x\|_\infty<t$ is $F_s(t,x)$. By \eqref{eq:bilateral} and uniqueness,
\[
   \nu_t(dp)=e^{-tL(p)}t^s\prod_i C_{a_ib_i}H_i(t,|p_i|)\,dp,
\]
where $H_i$ uses the ordering for the sign of $p_i$. For uniqueness, both
transforms extend holomorphically to the tube over the box by domination
using the corners of slightly larger compact boxes. Successive one-variable
identity theorems give equality on $i\R^d$, so Fourier uniqueness applies.

For every bounded Borel set $E$ the locally finite measures
$\sigma_t=e^{tL}\nu_t$ satisfy
\[
 \sigma_{2t}(E)=\int_{p\in E}e^{-2t(A-L(p))}\,d\mu
 \le\int_{p\in E}e^{-t(A-L(p))}\,d\mu=\sigma_t(E).
\]
Dividing densities gives
\begin{equation}\label{eq:two-times}
 R_s(t,p):=2^s\prod_i\frac{H_i(2t,|p_i|)}{H_i(t,|p_i|)}\le1
 \qquad (p_1\cdots p_d\ne0).
\end{equation}
Initially the inequality holds almost everywhere. On compact $q$-intervals
away from zero the integrand in \eqref{eq:bilateral} is bounded by a constant
times $e^{-tr}r^{b-1}(1+r)^{(a-1)_+}$. Hence both densities are continuous
in every open orthant, and a strict violation would persist on a ball.

\smallskip\noindent\emph{Independent limits.}
In the original order $(a,b)$ the limits of the single ratio $H_i(2t,q)/H_i(t,q)$
are $2^{-b},2^{-a},2^{-h_+}$ as $p$ tends to $+\infty,-\infty,0^+$,
respectively. For the first limit divide $H_{ab}$ by $(2q)^{a-1}$. For $2q\ge1$
the remaining factor $(1+r/(2q))^{a-1}$ is at most $(1+r)^{(a-1)_+}$, giving
the limit $\Gamma(b)t^{-b}$ for the rescaled integral. Reflection gives the second.
For the third, the three possibilities at zero differ.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item If $h>0$, dominated convergence gives $H_{ab}\to\Gamma(h)t^{-h}$.
For $2q\le1$ use $e^{-tr}r^{h-1}$ when $a\le1$ and
$e^{-tr}r^{b-1}(1+r)^{a-1}$ otherwise.
\item If $h<0$, putting $r=2qv$ gives $H_{ab}/(2q)^h\to
\int_0^\infty v^{b-1}(1+v)^{a-1}dv$ by domination by this integrable kernel.
The limit is independent of $t$.
\item If $h=0$, then $H_{ab}=\log(1/(2q))+O_t(1)$. The integral below $2q$
is bounded by the same substitution, and above $1$ by integrating $e^{-tr}/r$.
On $[2q,1]$ the absolute difference of the integrand from $1/r$ is at most
$t+2bq/r^2$ since $a-1=-b$. Its integral stays bounded.
\end{itemize}
In coordinate $i$ choose $p_i=N,-N$ or $1/N$ according as the minimum in
$\kappa_i=\kappa(a_i,b_i)$ is $b_i,a_i$ or $(a_i+b_i-1)_+$. As $N\to\infty$
the finite product in \eqref{eq:two-times} tends to $2^{s-K}$, so $s\le K$.
In fact, for arbitrary $s\ge0$ and fixed $t>0$,
\begin{equation}\label{eq:sharp-ratio}
  \sup_{p_1\cdots p_d\ne0} R_s(t,p)=2^{s-K}.
\end{equation}
The upper bound follows by applying \eqref{eq:two-times} at the constructed
endpoint $K$ and multiplying by $2^{s-K}$.
\end{proofcand}

\paragraph{Earlier transforms for one pair.}
After multiplication by $t^{a+b}$, \eqref{eq:bilateral} is the bilateral gamma
density with both rates $t$ \cite[(3.1)--(3.2)]{KuechlerTappe}. The scalar
CM property of $(1+1/t)^\alpha$ for $\alpha\ge0$ is also used in
\cite[Lemma~5.2]{SeredynskaHanyga}. There is another way to obtain sufficiency
for a whole pair. For $a,b\le1$ and $h>0$ the function
$\omega(y)=a|y+1|+b|y-1|-h|y|$ has successive slopes $-1,2a-1,1-2b,1$,
all of modulus at most one, and agrees with $|y-(b-a)|$ outside $[-1,1]$. Apply Kerov's theorem
\cite[Theorem~7.1 and the identity following it]{FarautFourati} to this continuous
diagram with $\omega''/2=a\delta_{-1}+b\delta_1-h\delta_0$.
The Stieltjes transform of the resulting probability measure on $[-1,1]$ is
$z^h/((z+1)^a(z-1)^b)$. For equal weights $u\ge1$, the transform identity in
\cite[Proposition~4.1]{Demni} treats $(z/(z^2-1))^u$ as a generalized Stieltjes
transform of order $u$. The moments in its proof give masses $2^{-u}$ at $\pm1$
and density $2^{1-u}|v|\,h_u(v^2)$ on $(-1,1)$, where $h_u$ is the function $h$
defined there. The density displayed in that proposition is misprinted, with total
mass $3/2$ at $u=2$. In each case homogenising gives a positive mixture of
$(t-vx)^{-\lambda}$ with $|v|\le1$ and $\lambda=1$ or $u$, respectively.
Indeed take $z=t/x$ for $0<x<t$ and extend by real analyticity. For $a\le1<b$
start from $(a,1)$, and for $1<a\le b$ from $(a,a)$, restoring the remaining
facet power by gamma integration. The case $h\le0$ needs only the gamma pair.
The proof above keeps $p$ fixed and also identifies the sharp comparison
\eqref{eq:sharp-ratio}.

\subsection{What vertex rays and pure derivatives detect}\label{sec:gap}

\begin{proposition}[the vertex gap]\label{prop:gap}
Write $m_i=\min(a_i,b_i)$, $M_i=\max(a_i,b_i)$ and $B=\sum_i m_i$.
The strongest vertex condition is $s\le B$. This is also necessary and
sufficient for $(-1)^nD_v^n F_s(y)\ge0$ for every $n$ and every $y,v\in C$.
The gap between this condition and Theorem~\ref{thm:opposite} is
\begin{equation}\label{eq:gap}
 B-K=\sum_i\delta_i,\qquad
 \delta_i=m_i-\kappa_i=\min\{m_i,(1-M_i)_+\}.
\end{equation}
It is positive exactly when some pair has both weights below one, and is
at most $d/2$, with equality only if all weights are $1/2$.
\end{proposition}

\begin{proofcand}
Along a vertex ray $(1,\epsilon)$ exactly one form per pair grows.
Its exponent is $a_i$ when $\epsilon_i=1$ and $b_i$ otherwise.
Choose the cheaper form in each pair. The resulting growth exponent $s-B$
is maximal by Proposition~\ref{prop:vertex}, or directly by \eqref{eq:weighted}.
If positive, some first derivative along that ray is positive and stays
positive on perturbing the ray into $C$.

Conversely for $y=(t,x)$, $v=(\tau,\xi)$, put $c=\tau/t$ and
$r_i^\pm=(\tau\pm\xi_i)/(t\pm x_i)$. With weights $(t\pm x_i)/(2t)$ the
two rates average to $c$, so one is at least $c$. For $n\ge1$ this gives
\[
 \frac{(-1)^n D_v^n\log F_s(y)}{(n-1)!}
 =\sum_i\big(a_i(r_i^+)^n+b_i(r_i^-)^n\big)-sc^n\ge (B-s)c^n .
\]
For $s\le B$ the product rule applied to $D_vF_s=F_sD_v\log F_s$ gives
the pure signs by induction. Finally, subtracting the pair contributions
gives \eqref{eq:gap}. Equivalently
$\delta_i=(1/2-\max\{|a_i-1/2|,|b_i-1/2|\})_+$, which gives the maximum
and its equality case.
\end{proofcand}

In dimension $d=2r$ take $r$ copies of the following asymmetric square.
\begin{equation}\label{eq:example-pairs}
 (a_1,b_1)=(2,3),\qquad (a_2,b_2)=(3/5,7/10).
\end{equation}
Here $K=23r/10$ and $B=13r/5$. At $s=5r/2$ every pure derivative passes,
while the left side of \eqref{eq:two-times} tends to $2^{r/5}$ along $r$ copies
of $(-N,1/N)$. For one block, the first pair attains its sharp limit at $-\infty$
and the second at zero. The exponent $s=23/10$ is admitted, but at $5/2$
the comparison fails by the limiting factor $2^{1/5}$. Thus the gap in $s$
is unbounded even with a fixed list of unequal weights. The gap in $u_0$
is $(B-K)/(d-1)\le d/(2(d-1))$ for $d\ge2$.

\subsection{Order and number of directions}\label{sec:witnesses}

Call a list of interior directions at an interior point a \emph{witness}
if its signed derivative is strictly negative. Write $N(s)$ for the least
order of a witness, with value $\infty$ if none exists, and count directions
up to positive rescaling. The two minima, order and number of directions,
need not be attained by the same witness.

\begin{theorem}[derivative tests]\label{thm:orders}
The following statements concern the whole cone, allowing the point and
directions to vary.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item For the square \eqref{eq:example-pairs}, $N(5/2)=8$ and
$N(s)\to\infty$ as $s\downarrow23/10$ from above. Two directions suffice
throughout $23/10<s\le13/5$.
\item For all weights $1/2$, set $N_d=N(d/4)$. Then $N_1=76$, $N_2=94$
and $88\le N_3\le114$. For $k=\lceil d/4\rceil$ one has
\begin{equation}\label{eq:dimension}
 \max\{b_d,6d+2\}\le N_d\le2\left\lceil512(k+4\sqrt{k}+10)^2\right\rceil,
 \qquad b_d=\begin{cases}
 76& d=1,\\
 94& d\text{ even},\\
 88& d\ge3\text{ odd}.
 \end{cases}
\end{equation}
\item On the half-weight square the minimum number of directions is three
for $0<s\le1/2$ and two for $1/2<s\le1$. At $s=1/2$ the first failing
order requires four directions. Three suffice at order $125$.
\item For the unequal pairs $(501/1000,1/2)$ and $(1/2,502/1000)$ at
$s=1/2$, every test with at most two directions passes, and three
directions give a witness at order $129$.
\end{enumerate}
\end{theorem}

Appendix~\ref{sec:directions} gives the proof of (a) and the all-order direction tests.
Appendix~\ref{sec:finite} gives the minima in dimensions one and two, the four-direction obstruction
and explicit witnesses.
Appendix~\ref{sec:dimension} gives the general bounds for $N_d$. The classification, divergence and all-order two-direction tests are
analytic. The individual minima and some bounds use exact finite computations
described with their proofs.

On the square, by Theorem~A, $V_u$ with $u_0=u_F=\tfrac12$ is not CM, although it satisfies $u_F\ge u_0$. In the chart $t=1$,
however, $V_u$ on the cube is a constant times $\prod_i(1-x_i)^{-u}(1+x_i)^{-u}$, a product of Laplace transforms of
gamma laws for every $u>0$. So on cubes a positive representation in the chart $t=1$ survives for every $u_0$, even
where the homogenisation is not CM. The next section gives a polytope on which none exists in that chart.

\section{Zeros of the adjoint in the tube}\label{sec:tube}

\begin{theoremB}\label{thm:tube}
Suppose $\alpha_P$ has a zero $\zeta\in\C^d$ with $\operatorname{Re}\zeta\in\interior P$ and $d\alpha_P(\zeta)\ne0$.
Let $u_0$ be a real number that is not a nonnegative integer, and let the $u_F$ be arbitrary real numbers. Then no positive measure $\nu$ on $\R^d$ satisfies
$V_u(x)=\int e^{-\langle\xi,x\rangle}d\nu(\xi)$ for $x\in\interior P$, and the homogenisation of $V_u$ is not CM on
$C$.
\end{theoremB}

\begin{proofcand}
Suppose $\nu$ exists. The integral converges absolutely on the tube $T=\interior P+i\R^d$ and defines a holomorphic
extension of $V_u$ there. Every $s_F$ has positive real part on $T$, so $g=V_u\prod_Fs_F^{u_F}$, with principal
powers, is holomorphic on $T$, and it equals $\alpha_P^{u_0}$ on $\interior P$. There $\alpha_P\,dg=u_0\,g\,d\alpha_P$,
and since both sides are holomorphic on the connected domain $T$, the identity holds on $T$. Near $\zeta$ choose
holomorphic coordinates $(w_1,\dots,w_d)$ with $w_1=\alpha_P$. Then $\alpha_P\,\partial g/\partial w_k=0$ for $k\ge2$,
so $g=G(w_1)$ near $\zeta$ with $w_1G'(w_1)=u_0G(w_1)$. Writing $G=\sum_{j\ge0}c_jw_1^j$, holomorphic at $0$, gives $(j-u_0)c_j=0$ for all $j$.
Since $g$ does not vanish on $\interior P$, it does not vanish identically near $\zeta$, so some $c_j\ne0$, and
$u_0=j$ is a nonnegative integer, a contradiction. If the homogenisation were CM with measure $\mu$, the image of $e^{-A}\mu$ under
$(A,p)\mapsto p$ would be such a $\nu$, because $V_u$ is the restriction of the homogenisation to $t=1$ up to a
positive constant.
\end{proofcand}

\begin{remark}\label{rem:tube}
Positivity of $\nu$ is used only to make the integral converge absolutely on $T$. So the same argument excludes every
signed measure $\nu$ with $\int e^{-\langle\xi,x\rangle}d|\nu|(\xi)<\infty$ for $x\in\interior P$. The hypothesis of
Theorem~B is also a failure of hyperbolicity. Put $e=(1,\operatorname{Re}\zeta)\in C$ and
$w=(0,\operatorname{Im}\zeta)$. By homogeneity $\alpha_C(w-ie)=(-i)^{n-d-1}\alpha_C(e+iw)=0$, so
$t\mapsto\alpha_C(w+te)$ has the non-real root $t=-i$, and $\alpha_C$ is not hyperbolic with respect to $e$. A
triangle's adjoint is constant, so by Lemma~\ref{lem:adjoint}(b) Theorem~B never applies to a polygon.
\end{remark}

\begin{example}[the cut cube]\label{ex:cutcube}
Let $P=[-1,1]^3\cap\{x_1+x_2+x_3\le5/2\}$. Its canonical function is
$\sum_v|\det(a_F)_{F\ni v}|/\prod_{F\ni v}s_F$, summed over its ten vertices, each on three facets: this is the dual-volume formula of Section~\ref{sec:setting}, applied to the simplicial polar. So, up to
a positive constant, its adjoint is
\[
  \alpha_P(x)=41-15(x_1+x_2+x_3)+(x_1x_2+x_1x_3+x_2x_3)+x_1x_2x_3 .
\]
With $r=43+4\sqrt{154}$, $a=\sqrt r$ and $b=-30a/(r+15)$ one has $a^2+2ab=41$ and $a^2b=-15(2a+b)$, so
$\zeta=(ia,ia,ib)$ is a zero of $\alpha_P$. It is simple, as $\partial\alpha_P/\partial x_3(\zeta)=-15-a^2+2ia\ne0$, and
its real part is the origin, an interior point of $P$. By Theorem~B, for every $u_0$ that is not a nonnegative integer, no positive measure
represents $V_u$ on $\interior P$ in this chart, and its homogenisation is not CM, whatever the $u_F$. Every vertex of
$P$ lies on exactly three of its seven facets, so by Proposition~\ref{prop:vertex} the unit path is not CM for
$u_0>\tfrac43$, which excludes the integers from $2$ on. So over all real $u_0$ the unit path is CM only at its
endpoints $u_0=0$ and $u_0=1$. Kohn et
al.~\cite[Example~3.13]{Polypols} give a perturbed cube with one vertex cut off whose adjoint surface is not
hyperbolic. By Remark~\ref{rem:tube}, the zero $\zeta$ shows the same failure here, with respect to the interior
point $(1,0)$ of $C$.
\end{example}

\section{Polygons}\label{sec:plane}

In this section $d=2$, $P$ is a convex $n$-gon, and $C\subset\R^3$. We list the vertices of $P$ as vectors
$v_1,\dots,v_n$ on the extreme rays of $C$ and the facet forms $\ell_1,\dots,\ell_n$ in cyclic order. So
$C^*=\{\eta:\langle v_j,\eta\rangle\ge0\ \forall j\}$, and $\Phi_j=C^*\cap\{\langle v_j,\cdot\rangle=0\}$ is the face of
$C^*$ dual to $v_j$. Put $m=n-3$, the degree of $\alpha=\alpha_C$. A \emph{residual line} is $\{\ell_F=\ell_G=0\}$ for
two non-adjacent facets $F,G$.

\begin{lemma}[the adjoint of a polygon]\label{lem:adjoint}
\begin{enumerate}[label=(\alph*)]
\item On each plane $\ell_F=0$, $\alpha=c_F\prod_G\ell_G$ with $c_F>0$, the product over the $m$ facets $G$ not equal
or adjacent to $F$. Hence $\alpha>0$ on $\overline C\setminus\{0\}$, and $\alpha$ vanishes on every residual line.
\item If $n\ge4$, $\alpha$ is hyperbolic, and its hyperbolicity cone $K$ contains $\overline C\setminus\{0\}$.
\item If $n=5$, $\alpha$ has signature $(1,2)$ and $K$ is one nappe of $\{\alpha>0\}$.
\end{enumerate}
\end{lemma}

\begin{proofcand}
(a) The residue of $\Omega_C$ along $\ell_F=0$ is the canonical function of the edge $F$ \cite{ABL}, a positive multiple
of $1/(\ell_{F_-}\ell_{F_+})$ restricted to that plane, where $F_\pm$ are the neighbours of $F$. Since
$\Omega_C=\alpha/\prod_G\ell_G$, this residue is $\alpha/\prod_{G\ne F}\ell_G$ on the plane, which gives the formula.
On $C$, $\alpha=\Omega_C\prod\ell_G>0$. A boundary ray of $C$ lies in the closed edge of some $F$, where the forms $\ell_G$
of non-adjacent facets are positive, so $\alpha>0$ there too.

(b) $\alpha$ is hyperbolic with respect to every point of $C$ \cite[Theorem~3.8]{Polypols}. Its hyperbolicity cone with
respect to $e\in C$ is the connected component of $\{\alpha\ne0\}$ containing $e$ \cite{Garding}. By (a),
$\overline C\setminus\{0\}$ is a connected subset of $\{\alpha>0\}$ containing $e$.

(c) Suppose $\alpha$ had rank at most $2$, so $\alpha=\lambda\mu$ with real or complex conjugate linear forms; complex
conjugate factors have only one real zero line, while $\alpha$ vanishes on the five distinct residual lines, so
$\lambda,\mu$ are real. By (a), on the plane of each edge $F$ the restriction of $\alpha$ is $c_F\ell_G\ell_{G'}$, with
two distinct simple zero lines, the residual lines on that plane. They are distinct because no three edge lines of a
convex polygon are concurrent: at most two supporting lines of a convex set pass through a finite point outside it,
and a vertex lies on exactly two edge lines. At infinity, concurrence would mean three parallel edge lines, whereas
in each unoriented direction a bounded convex polygon has only its two extreme supporting lines. Thus the same
nonconcurrency holds projectively and makes the five residual lines distinct. The plane of $F$ is neither $\lambda=0$ nor $\mu=0$,
since $\alpha$ does not vanish on it, so it meets each of them in one line. Hence each of its two residual lines lies
on exactly one of $\lambda=0$, $\mu=0$, one on each. Counting the pairs (edge, residual line on $\lambda=0$) in two
ways: each of the $5$ edges contributes one, and each residual line lies on exactly two edge planes, so $2k=5$ for the
number $k$ of residual lines on $\lambda=0$. This is impossible, so $\alpha$ has rank $3$. A hyperbolic quadratic form
with $\alpha(e)>0$ is $\le0$ on the $\alpha$-orthogonal complement of $e$, because $t\mapsto\alpha(w+te)$ has real
roots; so the signature is $(1,2)$, and $\{\alpha>0\}$ is two open nappes, one of them $K$.
\end{proofcand}

\begin{proposition}[the factorisation, and the exponent $\tfrac12$]\label{prop:half}
\begin{enumerate}[label=(\alph*)]
\item If $V_{u_1}$ is CM and $\alpha^{-(u_1-u_0)}$ is CM on $C$, then $V_{u_0}$ is CM. In particular $V_{1-s}$ is CM
whenever $\alpha^{-s}$ is.
\item For every convex polygon, $V_{1/2}$ is CM on $C$.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) $V_{u_0}=V_{u_1}\cdot\alpha^{-(u_1-u_0)}$, and $V_1=\Omega_C$ is CM.

(b) For a triangle $\alpha$ is a positive constant. For $n\ge4$, by Lemma~\ref{lem:adjoint}(b) and the Helton--Vinnikov
theorem in its homogeneous form \cite{HeltonVinnikov,LPR}, there are real symmetric $m\times m$ matrices $A_0,A_1,A_2$
and $c>0$ with $\alpha(y)=c\det A(y)$, $A(y)=\sum_iy_iA_i$, and $A(e)$ positive definite for some $e\in K$. Since
$\det A$ does not vanish on the connected set $K$, $A(y)$ is positive definite on all of $K$. Then
\[
  \alpha(y)^{-1/2}=c^{-1/2}\pi^{-m/2}\int_{\R^m}e^{-z^TA(y)z}\,dz=\Lap[\nu](y),
\]
where $\nu=c^{-1/2}\pi^{-m/2}\,\Phi_*(dz)$ with $\Phi(z)=(z^TA_iz)_i$ is a positive measure carried by
$K^*\subset C^*$. So $\alpha^{-1/2}$ is CM on $K\supset C$, and (a) with $s=\tfrac12$
applies.
\end{proofcand}

Part (b) gives the single exponent $\tfrac12$, not an interval around it, and part (a) with $u_1=1$ cannot reach
$u_0$ near $1$ unless $\alpha$ is a product of linear forms. Indeed, if $\alpha$ has a nonlinear real irreducible
factor, that factor's hyperbolicity cone is pointed (a ternary hyperbolic form whose cone contains a line depends on
two variables and splits into linear forms), so $K$ is pointed, and Wei's gap theorem \cite[Theorem~1.2]{Wei}
excludes $\alpha^{-s}$ for $s\in(0,1/(2(m-1)))$.

\begin{theoremC}\label{thm:crease}
Let $P$ be a convex polygon and $q$ a ternary quadratic form of signature $(1,2)$ such that one nappe $K$ of
$\{q>0\}$ contains $\overline C\setminus\{0\}$. Then $\Omega_Cq^{1/2}$ is CM on $C$. Its representing measure $\mu$
gives no mass to the edge rays of $C^*$ or to its apex, and on $\relint\Phi_j$ it is $q(v_j)^{1/2}\,\delta(\langle
v_j,\cdot\rangle)$. On $\interior C^*$ it has a nonnegative density $k$. In coordinates with $q(y)=y_0^2-|y'|^2$ and
$K=\{y_0>|y'|\}$,
\[
  k(\eta)=\frac1{2\pi}\int_{|u|<1}\Delta H_\eta(u)\,du,\qquad
  H_\eta(u)=\max_j\frac{v_{j,0}+\langle v_j',u\rangle}{\langle v_j,\eta\rangle},
\]
where $\Delta H_\eta$ is the measure on the creases of the convex piecewise-affine function $H_\eta$, each crease
weighted by the jump of the gradient across it. In particular $k(\eta)=0$ when a single index attains the maximum on
the whole disk, which happens near each face $\Phi_j$.
\end{theoremC}

\begin{proofcand}
\emph{Coordinates.} By Lemma~\ref{lem:linear} we may assume $q(y)=y_0^2-|y'|^2$ and $K=\{y_0>|y'|\}$; then
$K^*=\{\eta_0\ge|\eta'|\}$ and $v_{j,0}>|v_j'|$. Write $u_\theta=(\cos\theta,\sin\theta)$,
$u_\theta^\perp=(-\sin\theta,\cos\theta)$, $a_j(\eta)=\langle v_j,\eta\rangle$ and
$b_j(\theta)=v_{j,0}+\langle v_j',u_\theta\rangle\ge v_{j,0}-|v_j'|>0$.

\emph{The measure of $q^{-1/2}$.} For $y\in K$, $\int_0^{2\pi}d\theta/(y_0+\langle y',u_\theta\rangle)=2\pi q(y)^{-1/2}$.
Hence $q^{-1/2}=\Lap[\lambda]$ for the positive measure $\lambda=(2\pi)^{-1}\iota_*(d\rho\,d\theta)$,
$\iota(\rho,\theta)=\rho(1,u_\theta)$, on the boundary of $K^*$.

\emph{A primitive.} By Tonelli, $\Omega_Cq^{-1/2}=\Lap[F]$ with $F=1_{C^*}*\lambda$. Since $\langle v_j,\eta-\rho(1,
u_\theta)\rangle=a_j(\eta)-\rho\,b_j(\theta)$,
\[
  F(\eta)=\frac1{2\pi}\int_0^{2\pi}h_\theta(\eta)\,d\theta,\qquad h_\theta(\eta)=\max\big(0,\min_j\langle
  p_j(\theta),\eta\rangle\big),\quad p_j(\theta)=v_j/b_j(\theta).
\]
Each $h_\theta$ is continuous, piecewise linear, vanishes off $C^*$, and is Lipschitz with a constant bounded in
$\theta$; so $F$ is Lipschitz and vanishes off $C^*$, and $|F(\eta)|\le c|\eta|$.

\emph{Positivity.} For fixed $\theta$ the gradient of $h_\theta$ is piecewise constant, so its distributional Hessian is
carried by finitely many planar pieces. Where the minimum passes from $j$ to $k$ while staying positive, it is
$-dd^T\delta(\langle d,\eta\rangle)$ with $d=p_j-p_k$ (a concave kink). Where $\langle p_j,\eta\rangle$ attains the
minimum and crosses $0$, it is $p_jp_j^T\delta(\langle p_j,\eta\rangle)$ (a convex kink). With
$q(\partial)=\partial_0^2-\partial_1^2-\partial_2^2$ acting on $\eta$,
\[
  q(\partial)h_\theta=\sum(-q(d))\,\delta(\langle d,\eta\rangle)+\sum q(p_j)\,\delta(\langle p_j,\eta\rangle)
\]
on those pieces. Both coefficients are nonnegative: $q(p_j)=q(v_j)/b_j^2>0$, and $\langle d,(1,u_\theta)\rangle=1-1=0$
gives $d_0=-\langle d',u_\theta\rangle$, so $q(d)=d_0^2-|d'|^2\le0$. For a test function $\varphi\ge0$, Fubini gives
$\langle q(\partial)F,\varphi\rangle=(2\pi)^{-1}\int_0^{2\pi}\langle q(\partial)h_\theta,\varphi\rangle\,d\theta\ge0$.
So $\mu=q(\partial)F$ is a positive Radon measure, carried by $C^*$.

\emph{Its transform.} Let $\chi\in C_c^\infty$ be radial, nonincreasing in $|\eta|$, equal to $1$ near $0$, and
$\chi_R=\chi(\cdot/R)$. For $y\in C$,
$\int e^{-\langle\eta,y\rangle}\chi_R\,d\mu=\int F\,q(\partial)\big(e^{-\langle\eta,y\rangle}\chi_R\big)\,d\eta$. Since
$\langle\eta,y\rangle\ge c_y|\eta|$ on $C^*$ and $|F|\le c|\eta|$, the terms with derivatives of $\chi_R$ tend to $0$,
and the main term tends to $q(y)\Lap[F](y)$. The left side increases to $\Lap[\mu](y)$. So
$\Lap[\mu]=q\,\Omega_Cq^{-1/2}=\Omega_Cq^{1/2}$, which is therefore CM.

\emph{Structure.} Each $q(\partial)h_\theta$ is carried by planes, so it gives no mass to a line, and neither does
their average: $\mu$ has no mass on the edge rays of $C^*$ or at $0$. Near a point of $\relint\Phi_j$, $a_j$ is small
and the other $a_i$ are bounded below, while the $b_i$ are bounded above and below. So on a neighbourhood $U$, for every
$\theta$, $h_\theta=\max(0,a_j/b_j(\theta))$. There $q(\partial)h_\theta=q(p_j)\,\delta(a_j/b_j)=(q(v_j)/b_j)\,\delta(a_j)$,
and averaging, $\mu|_U=q(v_j)\,(2\pi)^{-1}\int_0^{2\pi}b_j^{-1}d\theta\;\delta(a_j)=q(v_j)^{1/2}\delta(a_j)$, by the
second step at $y=v_j$. Inside $C^*$ only the interface terms remain. For each fixed angle, triple ties have zero interface area since three
vertices are affinely independent. Tangencies have zero weight as shown below. The following simple-switch
calculation applies for almost every $\eta\in\interior C^*$. For each
$\theta$, the minimum of $a_i/b_i(\theta)$ switches between indices $j,k$ at the zeros $\theta^*$ of
$g(\theta)=a_j/b_j(\theta)-a_k/b_k(\theta)$ at which $j$ and $k$ are both minimal. Since $\partial_\theta\langle
d(\theta),\eta\rangle=g'(\theta)$, the coarea formula shows that the averaged interface measure has the density
\[
  k(\eta)=\frac1{2\pi}\sum_{\theta^*}\frac{-q(d(\theta^*))}{|g'(\theta^*)|}.
\]
At a switching angle put $\rho=a_j/b_j=a_k/b_k$ and $c=v_j/a_j-v_k/a_k$. Then $d=\rho c$,
$g'(\theta^*)=-\rho^2\langle c',u_{\theta^*}^\perp\rangle$, and $\langle c,(1,u_{\theta^*})\rangle=0$ gives
$-q(c)=\langle c',u^\perp_{\theta^*}\rangle^2$. So each switching angle contributes
$|\langle c',u_{\theta^*}^\perp\rangle|$. At a tangency, where $g'=0$, also $-q(d)=0$, and the contribution
$-q(d)/|g'|=|g'|/\rho^2=|\langle c',u_{\theta^*}^\perp\rangle|$ tends to $0$; tangencies carry no mass.

On the other side, $H_\eta(u_\theta)=1/h_\theta(\eta)$ on $\interior C^*$, so the switching angles are where the unit
circle crosses a crease of $H_\eta$ between pieces with slopes $v_j'/a_j$ and $v_k'/a_k$, whose difference is $c'$.
Integrating $\langle\nabla H_\eta(u_\theta),u_\theta\rangle$ over the arcs of the circle on which one piece is
active, and using $\int_{\theta_1}^{\theta_2}u_\theta\,d\theta=u_{\theta_1}^\perp-u_{\theta_2}^\perp$, gives the sum over
crossings of $\langle w_{\mathrm{new}}'-w_{\mathrm{old}}',u^\perp_{\theta^*}\rangle$, where $w'$ denotes the slope of
the active piece; convexity makes each term nonnegative, so it equals $|\langle c',u^\perp_{\theta^*}\rangle|$. Hence
$2\pi k(\eta)=\int_0^{2\pi}\partial_rH_\eta(u_\theta)\,d\theta=\int_{|u|<1}\Delta H_\eta$, by the divergence theorem.
\end{proofcand}

Such a $q$ exists for every polygon: in an affine chart where $P$ is bounded, $y_0^2-|y'|^2/R^2$ works once $R$
exceeds the distance from the origin to every vertex.

\begin{theoremD}\label{thm:obstruction}
Let $P$ be a convex $n$-gon and $v$ one of its vertices.
\begin{enumerate}[label=(\alph*)]
\item If $n\ge4$ and $u_0>1+1/(n-3)$, then $V_{u_0}(y+\lambda v)\to\infty$ as $\lambda\to\infty$ for every $y\in C$.
So the unit path is not CM for any $u_0>1+1/(n-3)$.
\item For $q$ as in Theorem~C and $\tau>\tfrac12$, $\Omega_C(y+\lambda v)\,q(y+\lambda v)^\tau\to\infty$. So
$\Omega_Cq^\tau$ is not CM.
\end{enumerate}
\end{theoremD}

\begin{proofcand}
The vertex $v$ lies on the planes of its two edges $F,F'$ and on no other facet plane, and $\alpha(v)>0$ by
Lemma~\ref{lem:adjoint}(a). So
\[
  V_{u_0}(y+\lambda v)=\frac{\alpha(y+\lambda v)^{u_0}}{\ell_F(y)\,\ell_{F'}(y)\prod_{G\ne F,F'}\big(\ell_G(y)+
  \lambda\ell_G(v)\big)}\sim\frac{\alpha(v)^{u_0}}{\ell_F(y)\ell_{F'}(y)\prod_{G\ne F,F'}\ell_G(v)}\,\lambda^{mu_0-(n-2)},
\]
with $n-2=m+1$; the exponent $mu_0-m-1$ is positive exactly when $u_0>1+1/m$. The same computation at $u_0=1$ gives
$\Omega_C(y+\lambda v)\asymp\lambda^{-1}$ for every $n\ge3$, and $q(y+\lambda v)\sim q(v)\lambda^2$ with $q(v)>0$, so
$\Omega_Cq^\tau\asymp\lambda^{2\tau-1}$. A CM function is nonincreasing along $v\in\overline C$ (Section~\ref{sec:setting}).
\end{proofcand}

Part (a) is also the case $k=2$ of Proposition~\ref{prop:vertex}, which needs nothing about $\alpha$ beyond
$\alpha_C=\Omega_C\prod_F\ell_F$.

The representing distribution can also be followed to the faces of $C^*$, which explains where the threshold comes
from. Let $p$ be $\alpha$ (with $n\ge4$) or $q$, of degree $m_p$, hyperbolic with cone $K\supset\overline
C\setminus\{0\}$. For each real $s$, G\aa rding's Riesz distribution $R_s$ is supported in $K^*$, has Laplace transform
$p^{-s}$ on $K$ and depends entire-analytically on $s$ \cite[Theorems~3.1 and 4.1]{Garding}. So $\Omega_Cp^{-s}$ is the
transform of $1_{C^*}*R_s$. For real $\beta$ let $U_\beta$ be the entire family of distributions on $\R$ equal to
$a_+^{\beta-1}/\Gamma(\beta)$ for $\beta>0$, with $U_0=\delta$.

\begin{proposition}[the kernel near a face]\label{prop:face}
For every real $s$ and every vertex $v_j$, on a neighbourhood of each point of $\relint\Phi_j$,
\[
  1_{C^*}*R_s=p(v_j)^{-s}\,U_{m_ps+1}(\langle v_j,\cdot\rangle).
\]
$U_\beta$ is a positive measure iff $\beta\ge0$. So along the unit path ($p=\alpha$, $s=1-u_0$) the kernel near every
face is positive for $u_0<1+1/m$ and is not a positive measure for $u_0>1+1/m$. For $p=q$ and $s=-\tau$ it is
$q(v_j)^\tau U_{1-2\tau}$, equal to the face layer $q(v_j)^{1/2}\delta$ of Theorem~C at $\tau=\tfrac12$.
\end{proposition}

\begin{proofcand}
Fix $\eta^\circ\in\relint\Phi_j$, so $\langle v_i,\eta^\circ\rangle>0$ for $i\ne j$. Since $v_j\in K$, there is
$c>0$ with $\langle v_j,\xi\rangle\ge c|\xi|$ on $K^*$. Take a neighbourhood $U$ of $\eta^\circ$ on which
$|\langle v_j,\eta\rangle|\le\varepsilon$ and $\langle v_i,\eta\rangle\ge\delta$ for $i\ne j$, with
$\varepsilon\max_i|v_i|<c\delta$. If $\xi\in K^*$ and $\langle v_j,\xi\rangle\le\langle v_j,\eta\rangle$ for some
$\eta\in U$, then $|\xi|\le\varepsilon/c$, so $\langle v_i,\xi\rangle<\delta\le\langle v_i,\eta\rangle$: the other
constraints of $\eta-C^*$ are inactive. For $\varphi\in C_c^\infty(U)$ put
$\Psi(\xi)=\int1_{C^*}(\eta-\xi)\varphi(\eta)\,d\eta$ and $\Psi_j(\xi)=\int H(\langle v_j,\eta-\xi\rangle)
\varphi(\eta)\,d\eta$, with $H$ the Heaviside function. They are smooth, agree on a neighbourhood of $K^*$, and there
vanish outside a fixed compact cap. So a common smooth compact cutoff may be inserted before pairing with $R_s$, and
$\langle1_{C^*}*R_s,\varphi\rangle=\langle R_s,\Psi\rangle=\langle R_s,\Psi_j\rangle$ for every $s$. The last pairing is
the pullback by $\langle v_j,\cdot\rangle$ of $H$ convolved with the pushforward of $R_s$ under $\langle
v_j,\cdot\rangle$, which is proper on $K^*$. That pushforward has transform $p(\sigma v_j)^{-s}=p(v_j)^{-s}
\sigma^{-m_ps}$, so it is $p(v_j)^{-s}U_{m_ps}$, and $H*U_{\beta}=U_{\beta+1}$.

For $\beta>0$, $U_\beta$ is a positive function. For $\beta=-k$, $k\ge0$ an integer, $U_\beta=\delta^{(k)}$, positive
only for $k=0$. For other $\beta<0$, on $a>0$ it is the function $a^{\beta-1}/\Gamma(\beta)$. That function is
negative when $\Gamma(\beta)<0$. When $\Gamma(\beta)>0$ it is positive but not integrable near $0$, so it is not the
restriction of a positive Radon measure. If $\Omega_Cp^{-s}$ were CM, its representing measure would equal $1_{C^*}*R_s$ by uniqueness of the Laplace
transform, and so would be locally $p(v_j)^{-s}U_{m_ps+1}$.
\end{proofcand}

So Theorem~D can also be read off the faces: the threshold is where the face layer is a pure $\delta$. Below it,
the kernel is positive near every point of each face's relative interior. This localization alone does not exclude
an obstruction in the interior of $C^*$, on its edge rays, or at its apex.

For $p=q$ and $\tau<\tfrac12$ there is no such obstruction. Replace the light-cone measure of Theorem~C by the Riesz
measure of $q^{-s}$, $s=1-\tau>\tfrac12$, which has a density. The crease sign survives, because the null rays of the
light cone become timelike rays.

\begin{proposition}[the exponents below $\tfrac12$]\label{prop:below}
Let $P$ and $q$ be as in Theorem~C, let $0<\tau<\tfrac12$, and put $s=1-\tau$ and $c_s=(2s-1)/(2\pi\Gamma(2s))$. Then
$\Omega_Cq^\tau$ is CM on $C$. Its representing measure gives no mass to $\partial C^*$. In the coordinates of
Theorem~C it has on $\interior C^*$ the density
\[
  k_\tau(\eta)=c_s\Big[(2s-1)\int_{|u|<1}(1-|u|^2)^{s-\frac32}\,\frac{q(v_j)\,a_j^{2s-2}}{b_j(u)^{2s}}\,du
  +\sum_g|c_g'|\,(1-\delta_g^2)\int_g(1-|u|^2)^{s-\frac32}H_\eta^{1-2s}\,d\ell\Big].
\]
Here $a_j=\langle v_j,\eta\rangle$, $b_j(u)=v_{j,0}+\langle v_j',u\rangle$, $H_\eta$ is as in Theorem~C, and $j=j(u)$
is an index attaining the maximum in $H_\eta(u)$. The sum runs over the creases $g$ of $H_\eta$ in the unit disk;
$c_g'$ is the jump of $\nabla H_\eta$ across $g$, and $\delta_g$ is the distance from $0$ to the line of $g$.
\end{proposition}

\begin{proofcand}
\emph{The measure of $q^{-s}$.} By Lemma~\ref{lem:linear} we may take $q(y)=y_0^2-|y'|^2$ and $K=\{y_0>|y'|\}$, so
$K^*=\{\eta_0\ge|\eta'|\}$. Write $\xi\in\interior K^*$ as $\xi=r\,e(u)$ with $r>0$, $|u|<1$ and
$e(u)=(1,u)/(1-|u|^2)^{1/2}$. Then $q(\xi)=r^2$ and $d\xi=r^2(1-|u|^2)^{-3/2}\,dr\,du$, so
$R_s=c_s\,q(\xi)^{s-3/2}1_{K^*}(\xi)\,d\xi=c_s\,r^{2s-1}(1-|u|^2)^{-3/2}\,dr\,du$ is a positive measure. Its transform at
$(1,0,0)$ is $c_s\Gamma(2s)\int_{|u|<1}(1-|u|^2)^{s-3/2}du=c_s\Gamma(2s)\cdot2\pi/(2s-1)=1$, finite because
$s>\tfrac12$. The identity component of the Lorentz group of $q$ is closed under transposition, preserves $q$, $K^*$
and Lebesgue measure, and acts transitively on $\{q=1\}\cap K$. So $\Lap[R_s]$ is invariant under it, and as it is
homogeneous of degree $-2s$, $\Lap[R_s]=q^{-s}$ on $K$. This
is the Wallach-set statement of \cite[Theorem~1.9]{ScottSokal} with its normalisation.

\emph{A primitive.} Put $F=1_{C^*}*R_s$, so $\Omega_Cq^{-s}=\Lap[F]$ by Tonelli. For $\xi=r\,e(u)$,
$\langle v_j,\eta-\xi\rangle=a_j(\eta)-r\,b_j(u)(1-|u|^2)^{-1/2}$, and $b_j(u)\ge v_{j,0}-|v_j'|>0$. So $\eta-\xi\in C^*$
iff $r\le(1-|u|^2)^{1/2}h_u(\eta)$, where $h_u(\eta)=\max\big(0,\min_j\langle p_j(u),\eta\rangle\big)$ and
$p_j(u)=v_j/b_j(u)$. Hence
\[
  F(\eta)=\frac{c_s}{2s}\int_{|u|<1}(1-|u|^2)^{s-\frac32}\,h_u(\eta)^{2s}\,du .
\]
Since $h_u(\eta)\le c|\eta|$ uniformly in $u$, $F$ is continuous, vanishes off $C^*$, and $|F(\eta)|\le c|\eta|^{2s}$.

\emph{Positivity.} Fix $u$ and put $m(\eta)=\min_j\langle p_j,\eta\rangle$, so that $h_u^{2s}=\psi(m)$ with
$\psi(x)=x_+^{2s}$. This $\psi$ is $C^1$ since $2s>1$, and $\psi''=2s(2s-1)x_+^{2s-2}$ is locally integrable because $2s-2>-1$.
Where $m$ is linear and positive, $q(\partial)\psi(m)=2s(2s-1)m^{2s-2}q(p_j)$. Across a plane where the minimum passes
from $j$ to $k$ while staying positive, the gradient of $\psi(m)$ jumps, which contributes
$2s\,m^{2s-1}(-q(d))\,\delta(\langle d,\eta\rangle)$ with $d=p_j-p_k$. Across $\{m=0\}$ the gradient $\psi'(m)\nabla m$
is continuous, as $\psi'(0)=0$, so there is no layer. Both coefficients are nonnegative: $q(p_j)=q(v_j)/b_j^2>0$; and
$\langle d,(1,u)\rangle=1-1=0$ gives $|d_0|\le|u|\,|d'|$, so $q(d)\le0$ because $|u|<1$. For a test function
$\varphi\ge0$, Fubini gives $\langle q(\partial)F,\varphi\rangle\ge0$ as in Theorem~C, so $\mu=q(\partial)F$ is a
positive Radon measure carried by $C^*$.

\emph{Its transform.} The cutoff argument in the proof of Theorem~C, with $|F|\le c|\eta|^{2s}$ in place of
$|F|\le c|\eta|$, gives $\Lap[\mu]=q\,\Lap[F]=\Omega_Cq^{1-s}=\Omega_Cq^\tau$, which is therefore CM.

\emph{Structure.} For fixed $u$, the smooth part of $q(\partial)\psi(m)$ is a locally integrable function, and its
crease part is carried by $\{m>0\}$, where every $\langle v_j,\eta\rangle$ is positive. So both lie in
$\interior C^*$ up to a null set, and $\mu$ gives no mass to $\partial C^*$. On $\interior C^*$, all $a_j>0$ and $h_u=1/H_\eta(u)$, and
the smooth part gives the first term of $k_\tau$. For the creases, fix $\eta$ and a pair $j,k$, and put
$G(u)=\langle d(u),\eta\rangle=a_j/b_j(u)-a_k/b_k(u)$. On $\{G=0\}$ put $\rho=a_j/b_j=a_k/b_k=1/H_\eta$ and
$c=v_j/a_j-v_k/a_k$. Then $d=\rho c$ and $\nabla_uG=-\rho^2c'$. Also $\langle c,(1,u)\rangle=0$, so the line
$\{G=0\}$ is $\{c_0+\langle c',u\rangle=0\}$, at distance $\delta=|c_0|/|c'|$ from $0$, and
$-q(c)=|c'|^2-\langle c',u\rangle^2=|c'|^2(1-\delta^2)$. The part of this line where $j$ and $k$ attain the maximum of
$H_\eta$ is a crease $g$, and $c'$ is the jump of $\nabla H_\eta$ across it. By the coarea formula in $u$, the averaged
crease measure has the density
$c_s\int_g(1-|u|^2)^{s-3/2}\rho^{2s-1}(-q(d))\,|\nabla_uG|^{-1}d\ell=c_s|c'|(1-\delta^2)\int_g(1-|u|^2)^{s-3/2}H_\eta^{1-2s}d\ell$.
\end{proofcand}

Two limits check the formula. Near $\relint\Phi_j$, where the index $j$ is active on the whole disk, only the first
term remains. Since $b_j(u)(1-|u|^2)^{-1/2}=\langle v_j,e(u)\rangle$, Lorentz invariance gives
$k_\tau=q(v_j)^\tau a_j^{-2\tau}/\Gamma(1-2\tau)$, which is $q(v_j)^\tau U_{1-2\tau}(a_j)$ of
Proposition~\ref{prop:face}. As $\tau\to\tfrac12$, on $\interior C^*$ the first term tends to $0$, since
$c_s(2s-1)\int(1-|u|^2)^{s-3/2}du$ does. On each crease the weight $(2s-1)(1-|u|^2)^{s-3/2}d\ell$ concentrates at the
points where the crease meets the unit circle, and each such point contributes
$(2\pi)^{-1}|c'|(1-\delta^2)^{1/2}=(2\pi)^{-1}|\langle c',u^\perp\rangle|$ in the limit. That is the switch-angle form
of the density in Theorem~C.

\begin{corollaryE}\label{cor:polygons}
\begin{enumerate}[label=(\alph*)]
\item For every convex pentagon, $V_{u_0}$ is CM for $u_0\in[0,\tfrac32]$ and not CM for $u_0>\tfrac32$.
\item If the adjoint of a convex polygon factors as $\alpha=q\lambda_1\cdots\lambda_r$ with $q$ of signature $(1,2)$
and real linear forms $\lambda_i$, then $V_{u_0}$ is CM for every $u_0\in[0,1]$. The regular hexagon is an example.
\item For every convex polygon and $q$ as in Theorem~C, $\Omega_Cq^\tau$ is CM iff $\tau\le\tfrac12$.
\end{enumerate}
\end{corollaryE}

\begin{proofcand}
(a) By Lemma~\ref{lem:adjoint}(c), $\alpha$ satisfies the hypothesis on $q$ in Theorem~C. So
$V_{3/2}=\Omega_C\alpha^{1/2}$ is CM. For $u_0\in[0,1]$, $V_{u_0}=V_{3/2}\,\alpha^{-(3/2-u_0)}$ with
$\tfrac32-u_0\in[\tfrac12,\tfrac32]$, and $\alpha^{-s}$ is CM on $K$ for every $s\ge\tfrac12$
\cite[Theorem~1.9]{ScottSokal}; apply Proposition~\ref{prop:half}(a). For $u_0\in(1,\tfrac32)$,
$V_{u_0}=\Omega_C\alpha^{u_0-1}$ is the case $q=\alpha$, $\tau=u_0-1$, of Proposition~\ref{prop:below}. Theorem~D(a)
with $m=2$ gives the rest.

(b) Normalise every factor to be positive at a point $e\in C$. Each factor of a hyperbolic polynomial is hyperbolic,
and the hyperbolicity cone of a product is the intersection of the factors' cones \cite{Garding}; so by
Lemma~\ref{lem:adjoint}(b), $\overline C\setminus\{0\}$ lies in the nappe $K_q$ of $q$ containing $e$ and in each
$\{\lambda_i>0\}$. Then $V_{u_0}=\Omega_Cq^{1/2}\cdot q^{-(3/2-u_0)}\cdot\prod_i\lambda_i^{-(1-u_0)}$. The first factor
is CM by Theorem~C, the second by \cite[Theorem~1.9]{ScottSokal} since $\tfrac32-u_0\ge\tfrac12$, and the others are
gamma transforms since $1-u_0\ge0$.

For the regular hexagon centred at the origin, $\alpha$ is a cubic invariant under its symmetry group, which fixes
$t$ and acts on $x$ by the dihedral group of order $12$, since $\Omega_C$ and $\prod_F\ell_F$ are. Dihedral invariants
of degree at most $3$ in $x$ are spanned by $1$ and $|x|^2$, so $\alpha=at^3+bt|x|^2$. Opposite edges are parallel,
so three residual lines lie in $t=0$, where $\alpha$ vanishes automatically. The other six meet $t=1$ on a circle
$|x|=R$, by symmetry, and $\alpha$ vanishes there by Lemma~\ref{lem:adjoint}(a). So $\alpha=a\,t\,(t^2-|x|^2/R^2)$ with
$a>0$, of the form in (b).

(c) For $\tau\le0$, $\Omega_Cq^\tau=\Omega_Cq^{1/2}\cdot q^{-(1/2-\tau)}$ with $\tfrac12-\tau\ge\tfrac12$. The values
in $(0,\tfrac12)$ are Proposition~\ref{prop:below}, the value $\tfrac12$ is Theorem~C, and $\tau>\tfrac12$ is
Theorem~D(b).
\end{proofcand}

So for a pentagon the set of $u_0\ge0$ at which the unit path is CM is exactly $[0,\tfrac32]$. This agrees with a
scan of $55$ pentagons, which found no negative kernel value at any sampled point of the dual cone for
$u_0=1.1,1.2,\dots,1.5$ (Appendix~\ref{sec:computations}).

\section{Scope}\label{sec:scope}

Every result here is a proof candidate pending external review. No statement
has been formalized in a proof assistant. The checks in Appendix~\ref{sec:computations}
are supplementary. Exact integer and rational calculations enter the proofs
in Appendices~\ref{sec:directions}--\ref{sec:dimension} where explicitly indicated.
 Taken from the literature are the dual-volume formula and the residues of canonical forms
\cite{ABL,Lam}, the hyperbolicity of polygon adjoints \cite[Theorem~3.8]{Polypols}, the Helton--Vinnikov theorem
\cite{HeltonVinnikov,LPR}, the Lorentzian Wallach set \cite[Theorem~1.9]{ScottSokal}, G\aa rding's Riesz distributions
and hyperbolicity cones \cite{Garding}, the Bernstein--Hausdorff--Widder--Choquet theorem, and hypergeometric identities
\cite{DLMF}. The function $V_u$ is that of \cite{PavlovTelen}. Proposition~\ref{prop:endpoints} is
\cite[Remark~7.4]{G26b}. The general framework of numerators applied to Riesz distributions is \cite{MazzucchelliRaman}.

The original equal-weight ranges in Theorem~A and Proposition~\ref{prop:cubepath}, the tube-zero obstruction and its consequence for the cut cube, the crease-measure
representation of $\Omega_Cq^{1/2}$ with its face layers and the density of Proposition~\ref{prop:below}, the
vertex-ray obstructions, and the consequences for pentagons and polygons were not found in the sources searched. The
cut cube itself is close to an example of Kohn et al.~\cite[Example~3.13]{Polypols}, a perturbed cube with one vertex
cut off whose adjoint surface is not hyperbolic; the tube zero and its consequence for complete monotonicity are not
there. The sources searched were the works cited here, read in the passages named, and searches of the literature on
complete monotonicity of canonical functions and of powers of hyperbolic polynomials, Riesz distributions on the
Lorentz cone, and the Wallach set. The harmonic analysis of Riesz distributions on homogeneous cones was not searched in
depth, and the crease formula and the density may be known there in another form. No other novelty is claimed.

For unequal weights the one-pair sufficiency statements overlap the earlier
transforms discussed in Section~\ref{sec:opposite}. The criterion of
Theorem~\ref{thm:opposite} for two or more pairs, including its necessity, was not found
in a targeted search on generalized Stieltjes and Markov--Krein transforms, ratios of
Laplace transforms, multivariate gamma laws, and powers of products of linear forms.
That search was not exhaustive, and we make no priority claim for
the new cube results. The growth rate of $N_d$ between the linear and quadratic
bounds remains open, as does the first order with three directions on the
half-weight square at $s=1/2$, now between $95$ and $125$.

Other questions left open include polygons whose adjoint has an irreducible
factor of degree at least $3$, away from $u_0=1/2$, and general non-unit
weights on polygons beyond quadrilaterals. In dimension at least $3$ the results
concern cubes, vertex rays and the tube-zero obstruction.
 There the Riesz measure of a Lorentzian form has a density only for
$s>(d-1)/2$, so the argument of Proposition~\ref{prop:below} could reach only $\tau<(3-d)/2\le0$, and the light-cone
measure of Theorem~C has no direct analogue in the same form.

\appendix

\section{Computations}\label{sec:computations}

The computations in this appendix provide checks only. They are exact unless stated.
Each has a negative control that fails as it should, except where we say otherwise. The kernels of $V_{u_0}$ were
computed by a separate radial code for the inverse Laplace transform, used in the floating-point checks only.
\begin{itemize}[leftmargin=2em]
\item \emph{Lemma~\ref{lem:onefactor}, Theorem~A and Example~\ref{ex:cutcube}.} Exactly: the adjoint of the cut cube
against one computed from a triangulation, and its zero $\zeta$. At $30$ digits: each of the four steps in the proof
of Lemma~\ref{lem:onefactor} (the fractional integral, its derivatives, Pfaff's transformation and both Laplace
transforms at $t=\tfrac12,1,3$) against an independent computation for eleven pairs $(u,\gamma)$, with relative
differences below $2\cdot10^{-29}$. Also the sign of $w$ at $49$ values of $A-1$ spread logarithmically over
$[10^{-6},10^{6}]$ for the eight pairs with $\gamma\le2u-1$, and $w(10^8)<0$ for the three others. For $d=2,3$ the
kernel of $\Omega_C^\beta$ on the cube, by numerical Laplace inversion on a grid of dual points, is negative somewhere
at each sampled $\beta<d/(d+1)$ and nowhere at the sampled $\beta>d/(d+1)$. The exponent of $F(t;p)$ as $t\to0$ is
$d-(d+1)\beta$ for $d=2,3,4$ (floating point). Controls: perturbing an exponent or a parameter in each step of the
lemma, shifting the exponent of $t$ in $F$, and replacing the adjoint by a product of facet forms each make the checks
fail.
\item \emph{Lemma~\ref{lem:adjoint}}, exactly, on five rational pentagons, a hexagon and a heptagon. The adjoint
computed from a triangulation of the dual polygon vanishes on every residual line. On each facet plane it is $c_F>0$
times the product of the non-adjacent facet forms. For the pentagons it has signature $(1,2)$, with every pair of
vertices in one nappe. A control that drops $c_F$ fails the facet-plane checks; the signature checks have no control
of their own.
\item \emph{Theorem~C}, in floating point. First, the crease formula against the kernel of $V_{3/2}$ from the radial
code, at $25$ points of each of four pentagons, $9$ to $13$ of them with $k>10^{-6}$: worst absolute difference
$5.1\cdot10^{-8}$. Second, without the radial code, the Laplace identity $\Omega_Cq^{1/2}=\Lap[k]+\sum_j(\text{face
layers})$ at three points for five pairs $(P,q)$: two pentagons with $q=\alpha$, the regular hexagon with $q$ the
quadric factor of its adjoint, and the regular pentagon and a triangle with random Lorentzian $q$. The integral uses a
seven-point rule on $N^2$ subtriangles, $N=24,48,96$. The relative differences halve with each doubling on four pairs
and extrapolate to at most $1.5\cdot10^{-4}$; on one thin pentagon they oscillate, extrapolated $6.1\cdot10^{-4}$. The
face layers carry $74\%$ to $92\%$ of the transform at $(1,0,0)$. Control: replacing the maximum in $H_\eta$ by a
minimum and dropping the face layers fails every row, the Laplace identity by a relative $1.0$ to $1.2$. A second
implementation, written separately and sharing no code with the first, compared the switch-angle and crease forms of
$k$ at $96$ points (agreement $2.7\cdot10^{-14}$; $29$ points with $k=0$, none negative) and the whole Laplace
identity on five pairs, to a relative $7.7\cdot10^{-5}$ at its finest level. On the thin pentagon its cubature
converged slowly, and the finer levels that brought it to $6.1\cdot10^{-5}$ were added after a first run missed the
preset tolerance. Each of its eleven planted defects made its target check fail.
\item \emph{Proposition~\ref{prop:face}}, in floating point: the formula against the radial code at $15$ points near
the faces of the dual cone of a pentagon, where one vertex constraint is active, for $u_0=1.2,1.4,1.55,1.7,1.9$, and at
$6$ such points on the regular hexagon for $u_0=1.2,1.3,1.4$. Worst relative differences are $1.5\cdot10^{-6}$ and
$2.5\cdot10^{-11}$. The kernel is negative at every such point with $u_0\in(1+1/m,1+2/m)$. Control: $\Gamma(ms+2)$ in place of $\Gamma(ms+1)$ fails.
\item \emph{Proposition~\ref{prop:below}}, in floating point: the density formula against the radial code for
$\tau=0.1,0.25,0.4,0.45$, at $25$ points inside the dual cone of each of three pentagons with $q=\alpha$ (so
$u_0=1+\tau$), and at $15$ points for a triangle with a random Lorentzian $q$. The worst absolute difference is
$6.3\cdot10^{-9}$, and the formula's values lie between $0.33$ and $2.71$. At $\tau=0$ the formula gives the kernel
$1$ of $\Omega_C$ to within $4.7\cdot10^{-13}$, and radial Gauss--Jacobi rules with $120$ and $240$ nodes agree to
$4.5\cdot10^{-11}$. These are observed differences, not certified error bounds; the adaptive angular integrator
emitted subdivision and integrand warnings. A first run with $60$ nodes had a largest $|k-1|$ of $2.2\cdot10^{-8}$,
exceeding the preset tolerance $10^{-8}$ at $\tau=0$ on one thin pentagon, two of whose vertices lie near the light
cone of $q$; the node count was raised before the run reported here. Controls: dropping the crease term fails every
comparison and every check at $\tau=0$, and evaluating at $s+0.05$ fails every comparison.
\item \emph{The interval $(1,\tfrac32)$ on pentagons}, in floating point, with no pass or fail. The scan predates
Proposition~\ref{prop:below} and is kept as an independent check on it. On $55$ pentagons of a two-parameter normal form, at $22$ to $70$ grid
points inside the dual cone and on five special rays each, the kernel of $V_{u_0}$ for $u_0=0.5,0.6,\dots,1.6$ shows no
negative value below $1.6$. The least value at $u_0=0.95$ is $0.7286$. At $u_0=1.6$ every pentagon has a negative
value on a special ray, as Theorem~D requires. Samples prove nothing beyond their points.
\end{itemize}

\section{Witnesses on a square}\label{sec:directions}

This appendix gives the analytic reductions in Theorem~\ref{thm:orders}.
We use $(c)_j=c(c+1)\cdots(c+j-1)$, with $(c)_0=1$.

\subsection{An exact reduction and a diverging order}\label{sec:diverge}

Take the pairs \eqref{eq:example-pairs}. Put $A=t+x_1$, $B'=t-x_1$,
$z=t+x_2$, $w=t-x_2$, $\sigma=s-2$, $a=3/5$ and $b=7/10$.
Expanding $(A+B')^2$ gives
\begin{equation}\label{eq:reduction}
 2^s F_s=\left((B')^{-3}+2A^{-1}(B')^{-2}+A^{-2}(B')^{-1}\right)
 H_\sigma(z,w),\qquad H_\sigma=(z+w)^\sigma z^{-a}w^{-b}.
\end{equation}
The first factor is CM and every cone direction increases $z,w$.
Thus nonnegative signed coordinate partials of $H_\sigma$ through order $n$
suffice for the full cone test through that order.

Conversely put $t=(z+w)/2$ and restrict to $x_1=t-\delta$, $x_2=(z-w)/2$
with $0<\delta<z+w$. Multiplication by $\delta^3$ changes the first factor
on the right to $(1+\delta/(z+w-\delta))^2$. This tends to one with all
fixed-order derivatives at every $z,w>0$. A strictly negative signed
partial therefore lifts at the same order for small enough $\delta$.
The coordinate directions lift to $(1,1,\pm1)/2$, and the strict inequality
persists on moving them into $C$. In particular the minimum order is exactly
the first order at which a coordinate partial has the wrong sign.

For $p=z/(z+w)$ normalize these partials by
\begin{align}
 C_{ij}(\sigma,p)
 &=\frac{(-1)^{i+j}z^iw^j\partial_z^i\partial_w^jH_\sigma}{H_\sigma}
 \notag\\
 &=\sum_{k=0}^i\sum_{\ell=0}^j
 \binom ik\binom j\ell(a)_{i-k}(b)_{j-\ell}(-\sigma)_{k+\ell}
 p^k(1-p)^\ell .\label{eq:normalized-pair}
\end{align}
The endpoint values of these polynomials are $(a)_i(b-\sigma)_j$ at zero
and $(a-\sigma)_i(b)_j$ at one. At $\sigma_* = a+b-1=3/10$ both are positive.
Theorem~\ref{thm:opposite} for one pair gives all signs of $H_{\sigma_*}$
in the positive quadrant. Each signed partial is nonincreasing in both
variables. If it vanished at an interior point, it would vanish everywhere
above that point in the coordinatewise order. This set meets every positive
ratio $z/w$, contradicting the endpoint values.

For fixed $m$ the finitely many $C_{ij}(\sigma_*,\cdot)$ with $i+j\le m$
therefore have a common positive minimum on $[0,1]$. They remain positive on
the entire interval for $\sigma_*\le\sigma<\sigma_*+\epsilon_m$ for some
$\epsilon_m>0$. By \eqref{eq:reduction} this controls all basepoints and
all lists of directions, even as either approaches the boundary. Thus
$N(s)>m$ on $23/10\le s<23/10+\epsilon_m$. For every $s>23/10$,
Theorem~\ref{thm:opposite} gives a finite violation. The lift and
Proposition~\ref{prop:gap} give exactly two directions throughout the gap.
Also $N(s)$ is nonincreasing, since multiplying by $t^{-(s-s')}$ for
$s'<s$ preserves every initial segment of the signed inequalities.

\subsection{The first failure at \texorpdfstring{$s=5/2$}{s = 5/2}}\label{sec:eight}

At $\sigma=1/2$, $H_\sigma$ is homogeneous of degree $-4/5$. Denote its
signed partials by $T_{ij}$. Euler's identity gives
$(i+j+4/5)T_{ij}=zT_{i+1,j}+wT_{i,j+1}$, so for the lower bound it suffices
to check total order seven. For $n=i+j$ put
\[
 P_{ij}=10^n(z+w)^n C_{ij}(1/2,z/(z+w)).
\]
In \eqref{eq:normalized-pair} the three rising factorials become products
with first terms $6,7,-5$ and step $10$, and the remaining factor is
$z^kw^\ell(z+w)^{n-k-\ell}$. This gives integer coefficients.
For each pair of rays $r,r'$ substitute $(z,w)=Ur+Wr'$. The table gives
the minimum over $0\le i,e\le7$ of the coefficient of $U^eW^{7-e}$ in
$P_{i,7-i}$, and an index attaining it.
\begin{center}
\begin{tabular}{cccc}
\toprule
$r$ & $r'$ & Minimum & $(i,e)$\\
\midrule
$(0,1)$ & $(1,2)$ & $42\,172\,416$ & $(3,7)$\\
$(1,2)$ & $(1,1)$ & $39\,734\,253$ & $(3,0)$\\
$(1,1)$ & $(2,1)$ & $39\,734\,253$ & $(3,7)$\\
$(2,1)$ & $(1,0)$ & $23\,008\,293$ & $(4,0)$\\
\bottomrule
\end{tabular}
\end{center}
These $256$ coefficients are obtained by ordinary multiplication, with
$aU+bW$ sending entry $e$ to $b p_e+a p_{e-1}$ for coefficient list $p$
padded by zeros. The four sectors cover the quadrant since their boundary
ratios $z/(z+w)$ are $0,1/3,1/2,2/3,1$. Hence every test in the open cone
is strictly positive through order seven. On the other hand
$P_{44}(1,1)=-1\,986\,259\,599$, which gives order eight by the lift.

For an explicit interior witness take $\delta=1/10000$, $\epsilon=\delta^2$,
$y=(1,1-\delta,0)$ and $v_\pm=(1,1-\epsilon,\pm(1-\epsilon))$. With
$c=(2-\epsilon)/(2-\delta)$ the coefficient of $U^4W^4$ in
\[
 \frac{(1-U-W)^{5/2}
 (1-(2-\epsilon)U-\epsilon W)^{-3/5}(1-\epsilon U-(2-\epsilon)W)^{-7/10}}
 {(1-c(U+W))^2(1-\delta(U+W))^3}
\]
is $D_{v_+}^4D_{v_-}^4F_{5/2}(y)/((4!)^2 F_{5/2}(y))$. Binomial expansion
through degree four in each variable places it strictly between $-13/1000$
and $-12/1000$. For comparison, changing only the numerator exponent to $23/10$ gives a
coefficient strictly between $10$ and $11$. These rational checks are included
in \texttt{examples.py}.

\subsection{When two directions suffice}\label{sec:two-suffice}

For general weights two directions suffice whenever
\[
  B-\max_i\delta_i<s\le B .
\]
Indeed choose a maximizing $i$. For each $j\ne i$ fix a sign $\epsilon_j$
making the growing exponent $m_j$. Restrict to $x_j=\epsilon_j(t-\eta)$,
leaving $t,x_i$ free, and multiply by $\prod_{j\ne i}2^{m_j}\eta^{M_j}$.
As $\eta\downarrow0$ the result tends locally with all fixed derivatives to
$t^{s-B+m_i}(t+x_i)^{-a_i}(t-x_i)^{-b_i}$. Its numerator exponent exceeds
$\kappa_i$. A signed partial in the two facet coordinates must fail by
Theorem~\ref{thm:opposite}, since coordinate signs imply all signs by
multilinearity. The coordinate directions lift to the two vertex rays
with fixed signs off $i$ and opposite signs at $i$, up to a common scale.
Strict failure persists for small positive $\eta$ and a perturbation into
the open cone. This covers the whole gap if only one $\delta_i$ is positive.

\subsection{When every two-direction test passes}\label{sec:two-pass}

On the half-weight square with $s=1/2$, fix $y=(t_0,x^0)$ and interior
directions $v=(1,u)$ and $w=(1,u')$. Consider $F_{1/2}(y+\lambda v+\mu w)$
for $\lambda,\mu\ge0$. Put
\[
 T=t_0+\lambda+\mu,\quad S=\lambda-\mu,\quad
 m_i'=(u_i+u_i')/2,\quad e_i=(u_i-u_i')/2 .
\]
By reflection suppose $e_i>0$ for now. Dividing the two forms in each pair
by $e_i$ gives $c_iT+S+h_i$ and $d_iT-S-h_i$, where
\[
 c_i=(1+m_i')/e_i,\qquad d_i=(1-m_i')/e_i,\qquad
 h_i=(x_i^0-m_i't_0)/e_i .
\]
Both $c_i,d_i>1$ since $|m_i'|+e_i<1$.

Introduce gamma variables $U_i,W_i$ of shape $1/2$ for the two inverse
powers. Writing the exponential as $e^{-(\cdots+pS)}$, we have
$p=U_1+U_2-W_1-W_2$. On $p>0$ fix $W_1,W_2$ and put
$(U_1,U_2)=(r,1-r)(p+W_1+W_2)$. The Jacobian cancels the power of the sum,
\[
 \frac{dU_1\,dU_2}{\sqrt{U_1U_2}}=\frac{dp\,dr}{\sqrt{r(1-r)}},
 \qquad 0<r<1 .
\]
Set $c=rc_1+(1-r)c_2$, $h=rh_1+(1-r)h_2$. Integration in $W_1,W_2$ leaves,
up to a positive constant, the integral against this measure of
\begin{equation}\label{eq:two-plane}
 e^{-p(cT+S+h)}
 \frac{T^{1/2}}{\sqrt{((c+d_1)T+h-h_1)((c+d_2)T+h-h_2)}} .
\end{equation}
Each bracket is the averaged plus form added to a minus form, hence positive
at the basepoint. Choose $j$ with $h_j\ge h$, breaking ties by index.
Then $\xi=(h_j-h)/(c+d_j)$ lies in $[0,t_0)$, and
\[
 \sqrt{\frac{T}{(c+d_j)T+h-h_j}}=(c+d_j)^{-1/2}(1-\xi/T)^{-1/2}.
\]
The binomial series on the right is a positive sum of $T^{-k}$, each a
Laplace transform in $(\lambda,\mu)$. The other inverse square root also
has a positive gamma representation. The exponential in \eqref{eq:two-plane}
has rates $p(c+1),p(c-1)>0$. On $p<0$ exchange $U,W$ and $c_i,d_i$, and
negate $S,h_i$. The hyperplane $p=0$ has zero gamma measure. All kernels are
measurable and Tonelli applies, with finite total mass given by the original
function at $\lambda=\mu=0$. Thus the signs hold in the open quadrant and
by smoothness at its origin. Continuity of each derivative covers $e_i=0$.

For $0<s<1/2$ multiply by $t^{-(1/2-s)}$. For the unequal example of
Theorem~\ref{thm:orders}(d) multiply instead by
$(t+x_1)^{-1/1000}(t-x_2)^{-2/1000}$. These CM factors preserve every
two-direction sign. The unequal example has $K=3/1000$, $B=1$.

\subsection{A fixed basis detects failure}\label{sec:basis}

Suppose all tests drawn from one fixed basis of interior directions pass at
every point, and let $L$ have those basis vectors as columns. For each $y\in C$
the function $q\mapsto F_s(y+Lq)$ is CM on the positive orthant, by
multilinearity. Its positive representing measure is finite by monotone
convergence as $q\downarrow0$. Transport by $L^{-T}$ and undo the tilt at
$y$ to obtain a measure representing $F_s$ on $y+L(0,\infty)^{d+1}$.

Any two such translates overlap on an open set by taking the basis coordinates
sufficiently large. Tilting at a point of this intersection gives finite
measures with identical Laplace transforms near zero. Uniqueness and removal
of the tilt identify the measures. The translates cover $C$, since from any
point one can move slightly backwards in every basis direction. The common
measure must be carried by $C^*$. Otherwise a point of its support outside
$C^*$ gives an interior $v$ and a neighbourhood of positive tilted mass
with $\langle v,\eta\rangle<-\epsilon$ for some $\epsilon>0$. The transform
on $y+\lambda v$ would grow at least exponentially, whereas $F_s$ grows at
most polynomially. Thus $F_s$ would be CM.

In particular every failure on a square can be detected with at most three
directions, allowing the order and basepoint to vary. For the half-weight
square $K=0$, $B=1$ and $\delta_1=\delta_2=1/2$. Together with the preceding
two arguments this gives the cutoff in Theorem~\ref{thm:orders}(c).
Explicit lists and the obstruction at the first failing order follow next.

\section{Exact derivative tests in low dimensions}\label{sec:finite}

We give the finite parts of Theorem~\ref{thm:orders}(b)--(d).
The rational examples and one-dimensional tests are in \texttt{examples.py}.
The square tests are in \texttt{squares.cpp}. The proofs use the sign
checks below together with reductions that apply at every point of the cone.

\subsection{Computing a witness at any basepoint}\label{sec:moments}

Put $\beta=\sum_i(a_i+b_i)-s>0$. Normalize the basepoint to $y=(1,x)$
and the directions to $(1,v_j)$. Let $J_y$ denote the signed derivative of
order $n$ divided by $F_s(y)(\beta)_n$. Use formal spatial variables $P_i$
and write
\[
 \prod_{j=1}^n(1+(v_j-x)\cdot P)=\sum_I c_I P^I .
\]
For each coordinate put $A_i=1/(1+x_i)$, $B_i=1/(1-x_i)$, and let $m_i(k)$
be the $k$th derivative at zero of
$(1-A_i u)^{-a_i}(1+B_i u)^{-b_i}$. Then
\begin{equation}\label{eq:moment}
 J_y=\sum_I c_I\,\frac{\prod_i m_i(I_i)}{(\beta)_{|I|}} .
\end{equation}
Indeed split each direction into $y$ and $(0,v_j-x)$. A spatial partial
of order $k$ has homogeneity $-\beta-k$, so the remaining signed radial
derivatives supply $(\beta+k)_{n-k}$. No representing measure is assumed.
Logarithmic differentiation gives $m_i(0)=1$, $m_i(1)=a_i A_i-b_i B_i$ and
\[
 m_i(k+1)=\big(m_i(1)+k(A_i-B_i)\big)m_i(k)
       + k A_iB_i(a_i+b_i+k-1)m_i(k-1),\qquad k\ge1 .
\]

In the table $\rho=999/1000$ multiplies each listed spatial direction.
The line uses signs $+,-$. The square uses $++,+-,-+,--$ in that order.
The triangle uses $(1,1),(-1,1),(0,-1)$. Every row has $s=d/4$. The
unequal weights are those of Theorem~\ref{thm:orders}(d). The last column
gives strict rational intervals $q<10^9J_y<q+1<0$ by \eqref{eq:moment}.
\begin{center}
\begin{tabular}{llclrr}
\toprule
Weights & Directions & $x$ & Multiplicities & $n$ & $q$\\
\midrule
Half & Line & $0$ & $38,38$ & 76 & $-68078$\\
Half & Square & $(0,0)$ & $23,24,24,23$ & 94 & $-3955$\\
Half & Triangle & $(0,7/20)$ & $42,42,41$ & 125 & $-1304$\\
Unequal & Triangle & $(0,11/32)$ & $43,43,43$ & 129 & $-25742$\\
Half & Triangle & $(0,0)$ & $36,36,72$ & 144 & $-193576$\\
Unequal & Triangle & $(0,0)$ & $36,36,72$ & 144 & $-58971$\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.62cm,y=1.62cm,font=\small]
  \definecolor{facetblue}{RGB}{24,72,100}
  \definecolor{pointred}{RGB}{163,59,19}
  \foreach \offset in {0,4.1}{
    \begin{scope}[shift={(\offset,0)}]
      \draw[gray!75,dashed] (-1,-1) rectangle (1,1);
      \draw[gray!45] (-1,0)--(1,0) (0,-1)--(0,1);
    \end{scope}
  }
  \draw[facetblue,thick] (-.999,-.999) rectangle (.999,.999);
  \foreach \i/\j/\k in {1/1/23,-1/1/24,1/-1/24,-1/-1/23}{
    \fill[facetblue] (.999*\i,.999*\j) circle (2.2pt);
    \node[facetblue] at (.74*\i,.74*\j) {$\k$};
  }
  \fill[pointred] (0,0) circle (2.3pt);
  \node[below,pointred,fill=white,inner sep=1pt] at (0,-.10) {$(0,0)$};
  \node at (0,-1.36) {Order $94$};
  \begin{scope}[shift={(4.1,0)}]
    \draw[facetblue,thick] (-.999,.999)--(.999,.999)--(0,-.999)--cycle;
    \foreach \i/\j in {-.999/.999,.999/.999,0/-.999}
      \fill[facetblue] (\i,\j) circle (2.2pt);
    \node[facetblue] at (-.61,.77) {$42$};
    \node[facetblue] at (.61,.77) {$42$};
    \node[facetblue,anchor=west] at (.12,-.80) {$41$};
    \fill[pointred] (0,.35) circle (2.3pt);
    \node[below,pointred,fill=white,inner sep=1pt] at (0,.25) {$(0,7/20)$};
    \node at (0,-1.36) {Order $125$};
  \end{scope}
\end{tikzpicture}
\caption{Two witnesses on the half-weight square at $s=1/2$ in the chart
$t=1$. The labelled points give direction multiplicities and the interior
dot marks the basepoint. The contraction by $999/1000$ places the directions
just inside the square. Any triangle in the square gives only nonnegative
tests at order $94$.}\label{fig:triangles}
\end{figure}

\subsection{From arbitrary directions to integer polynomials}\label{sec:recurrence}

By homogeneity it suffices to take time coordinates equal to one. The spatial
part of every direction is a convex combination of the vertices of the closed
cube. Multilinearity reduces the sign test to multisets of vertex directions.
A negative value on those rays persists after an interior perturbation.
If $T$ denotes any signed derivative of order $n$ with its list fixed, then
\[
   (\beta+n)T(y)=-D_yT(y).
\]
The right side appends one direction, fixed at the vector $y$ for this
evaluation. Since $\beta>0$, a check of every list and point at one order
implies all lower orders by descent.

For all facet weights $1/2$ and rational $s$, put
$z_i=(t+x_i)/(2t)$, $w_i=1-z_i$. Let $c_i$ count the plus signs among $n$
vertex directions in coordinate $i$. Choose an even integer $L$ with $Ls$
integral. Form the polynomial
\[
 P=L^n t^n\,\frac{T}{F_s}\prod_i z_i^{c_i}w_i^{n-c_i},
\]
homogenized to degree $n$ in each pair using $z_i+w_i=1$. Start with one.
To append $\epsilon\in\{-1,1\}^d$, write $Z_i=z_i$ for $\epsilon_i=1$ and
$Z_i=w_i$ otherwise. Multiply each monomial with powers
$\prod_i z_i^{k_i}w_i^{n-k_i}$ by
\begin{equation}\label{eq:step}
 L(n-s)\prod_i Z_i+
 \sum_i L\big(1/2+\epsilon_i(c_i-k_i)\big)(z_i+w_i)\prod_{j\ne i}Z_j .
\end{equation}
Then update the counts. Indeed for $D=D_{(1,\epsilon)}$,
$tD Z_i=1-Z_i$, $tD(1-Z_i)=-(1-Z_i)$ and
$tD\log F_s=s-\sum_i1/(2Z_i)$. Dividing the monomial by its normalizing
powers gives exponents summing to zero in each pair, hence logarithmic
derivative times $t$ equal to $\sum_i\epsilon_i(k_i-c_i)/Z_i$.
Differentiating also $t^{-n}$ gives \eqref{eq:step}.

For a homogeneous pair of variables $(X,Y)$ the substitutions
\begin{equation}\label{eq:split}
 (X,Y)=(U,U+W)\quad\text{and}\quad(X,Y)=(U+W,W),\qquad U,W\ge0,
\end{equation}
cover the quadrant. A polynomial with nonnegative coefficients after a
substitution is nonnegative on that piece. Otherwise we subdivide, alternating
the two axes for the square. A negative coefficient alone gives no conclusion
about values. One may drop nonnegative terms outside a rectangle containing
all negative coefficients and factor out the common monomial of the terms
retained. This gives a lower bound after restoring the monomial, which is
positive in the interior. The square computation extends the rectangle by
ten indices in each direction where available, and by fourteen for the
weighted sums below.

\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Domain & $s$ & $L$ & Order & Counts & Tests & Leaves\\
\midrule
Line & $1/4$ & 4 & 75 & 76 & 76 & 204\\
Square & $1/2$ & 2 & 93 & $142\,880$ & $18\,424$ & $103\,416$\\
Line & $63/256$ & 256 & 87 & 88 & 88 & 242\\
Square & $129/256$ & 256 & 87 & $117\,480$ & $15\,180$ & $84\,207$\\
\bottomrule
\end{tabular}
\end{center}
All these tests pass. On the line every count is tested. On the square the
$\binom{n+3}{3}$ count vectors are reduced by both sign reflections and
coordinate interchange. Each leaf certifies the entire corresponding region.
The maximum depths in the four rows are $3$, $9$, $4$ and $10$, respectively.
The first two rows and the explicit interior witnesses give $N_1=76$ and
$N_2=94$. The last two rows will be used for odd dimensions.

\subsection{Why the first failure requires four directions}\label{sec:four}

At a fixed basepoint let $T_k$ denote the signed derivative along the four
vertex rays with counts $k=(k_1,k_2,k_3,k_4)$ in the order above.
Here is a sufficient criterion for all tests of order $n$ whose normalized
spatial directions lie in a triangle in the closed square to pass.
Assume every $k$ with $T_k<0$ has all entries positive and satisfies
\begin{equation}\label{eq:neighbor}
 (k_j+1)T_k+k_i T_{k-e_i+e_j}\ge0\qquad(i\ne j).
\end{equation}
In particular no two neighbouring counts can both be negative.

Represent each direction by a convex coefficient vector $q_r$ on the four
vertices, for $1\le r\le n$. For directions in a triangle, represent the
three corners first and interpolate. Then the $q_r$ lie in a proper linear
subspace of $\R^4$. Write
\[
  Q(z)=\prod_r(q_r\cdot z)=\sum_k p_kz^k,\qquad p_k\ge0 .
\]
The signed test is $\sum_k p_kT_k$. Choose $b\ne0$ orthogonal to every
$q_r$ and fix $i$ maximizing $|b_i|$. For $T_k<0$ the coefficient of
$z^{k-e_i}$ in $D_bQ=0$ gives
\[
 k_i b_i p_k=-\sum_{j\ne i}(k_j+1)b_j p_{k-e_i+e_j}.
\]
Taking absolute values and applying \eqref{eq:neighbor} yields
\[
 -p_k T_k
 \le\sum_{j\ne i}p_{k-e_i+e_j}\frac{k_j+1}{k_i}(-T_k)
 \le\sum_{j\ne i}p_{k-e_i+e_j}T_{k-e_i+e_j}.
\]
All terms on the right are nonnegative. For this fixed $i$ the neighbour
sets on the right are disjoint as $k$ ranges over negative values. An
overlap would give two negative counts differing by $e_j-e_{j'}$,
contradicting \eqref{eq:neighbor}. Summation proves the criterion.

At $n=94$, \eqref{eq:step} and \eqref{eq:split} reduce $147\,440$ counts
to $19\,024$ orbits. The individual nonnegativity check certifies $19\,007$
orbits with $109\,074$ leaves of maximum depth $24$. We keep all seventeen
other representatives as possible exceptions, regardless of their actual sign.
All have four positive counts. For each such $k$ and each ordered $i\ne j$,
start with $k-e_i$ and append $i$ or $j$. When the signs in a coordinate
differ, multiply each polynomial by the facet factor of the other choice
in that coordinate. For equal signs multiply both by $z+w=1$. The resulting
polynomials have degree $95$ in each pair and the same positive normalizing
factor. Their weighted sum in \eqref{eq:neighbor} passes the subdivision check
in all $17\cdot12=204$ cases with $2\,568$ leaves of maximum depth $14$.
The check includes every ordered pair and so respects the square symmetries.

Consequently every list drawn from at most three directions passes at order
$94$ at every basepoint. The square witness in Figure~\ref{fig:triangles}
uses four, giving the matching minimum at that order. By the triangle
witness the first order attainable with three lies in $[95,125]$.

\section{Bounds in every dimension}\label{sec:dimension}

Throughout this appendix $F_s=t^{d/4}\prod_i(t^2-x_i^2)^{-1/2}$, so
$s=d/4$ and $\beta=3d/4$. We first obtain lower bounds that hold at
all basepoints, then construct upper bounds using the centre alone.

\subsection{Products and a linear lower bound}\label{sec:linear}

Pair the coordinates, retaining the same time variable. Each square passes
through order $93$ by Appendix~\ref{sec:recurrence}. For odd $d\ge3$ reserve
three coordinates and split their numerator exponent $3/4$ as $63/256$ on
a line and $129/256$ on a square. Both pass through order $87$. Projections
of interior directions are interior. The product rule now gives $N_d\ge b_d$
in \eqref{eq:dimension}.

For the linear bound normalize all time coordinates to one and take vertex
directions $v_j$. The coefficient of $u_1\cdots u_n$ in
$F_s(y-\sum_j u_jv_j)/F_s(y)$ is the corresponding signed derivative divided
by $F_s(y)$. Write $z=\sum_j u_j$. In one coordinate let $U,V$ sum the
variables carrying the plus and minus signs respectively, so $U+V=z$.
With $p=(1+x_i)/2$, $w=1-p$ the factor from this coordinate is
\[
 H=(1-U/p)^{-1/2}(1-V/w)^{-1/2}.
\]
Set $K_0=24$, $L=72$ and $\alpha_h=(K_0-h)_+/L$. We use a decomposition
into homogeneous polynomials $Q_h$ of degree $h$,
\begin{equation}\label{eq:triangular}
 H=\sum_{h\ge0}(1-z)^{-\alpha_h}Q_h(U,V),
 \qquad [U^rV^\ell]Q_h\ge0 .
\end{equation}
The identity defines the $Q_h$ successively by degree. Given the signs,
choose degrees $h_i$ in the product, with sum $m$. After inserting the
numerator $(1-z)^{d/4}$, the remaining inverse time power has exponent
\[
    \sum_i\alpha_{h_i}-d/4\ \ge\ (6d-m)/72 .
\]
If $m<n\le6d+1$ this is nonnegative. If $m=n$, only the constant of the
time factor is needed. Larger $m$ cannot contribute. Thus \eqref{eq:triangular}
gives $N_d\ge6d+2$.

\paragraph{Checking the decomposition.}
Put $D_j=L^j(1/2)_j$ and $B_{nh}=\prod_{v=0}^{n-h-1}(K_0-h+Lv)$ for
$h<K_0$, and define $E_{r\ell}=L^n r!\ell!\,p^r w^\ell[U^rV^\ell]Q_n$
for $n=r+\ell$. Extracting coefficients in \eqref{eq:triangular} and
homogenizing by $p+w=1$ gives
\begin{equation}\label{eq:triangular-rec}
 E_{r\ell}=D_rD_\ell(p+w)^n-
 \sum_{\substack{i\le r,\ j\le\ell\\ h=i+j<\min(K_0,n)}}
 \binom ri\binom\ell j B_{nh}p^{r-i}w^{\ell-j}E_{ij}.
\end{equation}
For $n<N=320$ this is checked by integer arithmetic and \eqref{eq:split}.
Reflection exchanges $r,\ell$ and $p,w$, leaving $25\,760$ cases with
$r\le\ell$. Only the rows $n<K_0$ need to be retained.

For $n\ge N$, $r\le\ell$, take $x=\min(r,K_0-1)$ and $y=N/2$. For each
summand let $a=x-i$, $b=y-j$. Divide \eqref{eq:triangular-rec} by $D_rD_\ell$
on $p+w=1$. An upper bound for the multiplier of $E_{ij}$ in the sum is
\begin{equation}\label{eq:tail}
 C_{xij}=\binom xi\binom yj
 \frac{B_{Nh}D_{a+b}}{D_xD_yD_{N-h}}
 \frac{a^a b^b}{(a+b)^{a+b}},\qquad 0^0=1 .
\end{equation}
Indeed with $u=r-i$ and $v=\ell-j$ the exact multiplier factors as
\[
 \left(\binom ri\frac{D_u}{D_r}\right)
 \left(\binom\ell j\frac{D_v}{D_\ell}\right)
 \frac{B_{nh}}{D_{n-h}}\,
 \frac{D_{u+v}}{D_uD_v}p^u w^v .
\]
The first factor has successive ratio
$(r+1)(u+1/2)/((u+1)(r+1/2))\le1$ as $r$ increases. The second is analogous,
and the third is nonincreasing in $n$ since $K_0/L<1/2$.
The last factor has maximum $g_{u+v}/(g_ug_v)$ at $p=u/(u+v)$, where
$g_j=(1/2)_j/j^j$ and $g_0=1$. This maximum is nonincreasing in each
index because $g_{j+1}/g_j$ decreases. In fact the logarithm of
$(t+1/2)t^t/(t+1)^{t+1}$ has derivative
\[
  (t+1/2)^{-1}-\int_t^{t+1}\frac{d\xi}{\xi}<0
\]
by strict convexity, with the ratio at zero obtained by continuity.
Substituting the lower indices $x,y,N,a,b$ gives \eqref{eq:tail}.

The needed $E_{ij}$ are already nonnegative. It remains to check, for
$x=0,\ldots,K_0-1$, the polynomials
\[
 (p+w)^{K_0-1}-
 \sum_{\substack{i\le x,\ j\ge0\\h=i+j<K_0}}
 C_{xij} E_{ij}(p,w)(p+w)^{K_0-1-h}\ \ge\ 0 .
\]
The calculation in \texttt{linear\_bound.py} rounds each $C_{xij}$ upwards
to a multiple of $1/(2^{24}D_{K_0-1})$ before subtraction. The finite part
uses $103\,157$ leaves of maximum depth seven. These last $24$ polynomials
pass without subdivision. This completes the sign check for all degrees.

There is also a shorter bound using no finite checks. The same maximum estimate
gives $D_{r+\ell}p^rw^\ell\le D_rD_\ell$. Thus $H-(1-z)^{-1/2}$ has
nonnegative coefficients and zero constant term. Expand the product by
choosing this difference in $m$ coordinates. It costs at least $m$ degrees
and leaves inverse time exponent $d/4-m/2$ after inserting the numerator.
The same degree argument gives $N_d\ge\lfloor d/2\rfloor+2$.

\subsection{Averaging opposite directions}\label{sec:average}

At the centre $(1,0)$, \eqref{eq:moment} uses the linear functional
\[
 \mathcal M(P^I)=\frac{\prod_i m(I_i)}{(\beta)_{|I|}},\qquad
 m(2j)=((2j-1)!!)^2,\quad m(2j+1)=0,\quad m(0)=1.
\]
Define $B_j=\mathcal M((1-\|P\|_2^2)^j)$. Two opposite vertices with spatial
signs $\epsilon,-\epsilon$ contribute $1-(\epsilon\cdot P)^2$. Its uniform
average is $1-\|P\|_2^2$. Thus $B_j$ is an average of normalized signed
derivatives for $j$ independently chosen opposite pairs. If $B_j<0$, some
list fails at order $2j$ and remains a witness on perturbation into the cone.
One can select the pairs in turn by retaining a negative conditional average.

With $D(z)=\sum_{\ell\ge0}m(2\ell)z^\ell/\ell!$ as a formal series, the
multinomial theorem gives
\begin{equation}\label{eq:average}
 B_j=\sum_{q=0}^j
 \frac{(-1)^q j!}{(j-q)!\,(\beta)_{2q}}\,[z^q]D(z)^d .
\end{equation}
A common spatial contraction by $\rho$ multiplies the summand by $\rho^{2q}$.
For $\rho=99999/100000$ the following orders $2j$ give strictly negative
averages by rational arithmetic in \texttt{examples.py}.
\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
$d$ & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
$2j$ &118&142&168&196&224&256&288\\
\midrule
$d$ &10&11&12&13&14&15&16\\
$2j$ &324&360&396&436&478&520&570\\
\bottomrule
\end{tabular}
\end{center}
In dimension three there is a shorter explicit list. Use each of the eight
spatial sign vectors fourteen times, then add one more copy each of $(1,1,1)$
and $(-1,-1,-1)$. Contract by $999999/1000000$. At order $114$,
$-13777<10^{12}J_{(1,0)}<-13776$ by \eqref{eq:moment}. Indeed a complete
block of eight factors is even in every variable, so the cross terms of
the last pair vanish under $\mathcal M$. This gives $88\le N_3\le114$.
No higher-dimensional order in this table is asserted to be minimal.

\subsection{A quadratic upper bound}\label{sec:quadratic}

Let $k=\lceil d/4\rceil$, $R=k+4\sqrt{k}+10$ and $M=\lceil512R^2\rceil$.
Suppose $B_j\ge0$ for $0\le j\le M$. We derive incompatible estimates of
a single mean.

\paragraph{The consequence of the signs.}
Take independent unit-rate gamma variables $U_i,W_i$ of shape $1/2$ and
$C_0$ of shape $k-d/4$, with $C_0=0$ for shape zero. Put
\[
 A=C_0+\sum_i(U_i+W_i),\qquad X_i=U_i-W_i,\qquad Y=X/A .
\]
Then $\|X\|_2\le A$. Changing to the sum and proportions in the gamma
density separates the factor $e^{-A}A^{\beta+k-1}$ from the proportions.
Thus $A$ has shape $\beta+k$ and is independent of $Y$.
The moment generating function of $X_i$ is $(1-u^2)^{-1/2}$, so
$\mathbb E Y^I=\prod_i m(I_i)/(\beta+k)_{|I|}$.
For $0<a<R$ put
\[
 g(a)=a^{\beta+k-1}\mathbb E(1-a^2\|Y\|_2^2/R^2)^M .
\]
Taking $k$ derivatives of $a^{\beta+k-1+\ell}/(\beta+k)_\ell$ gives
$(\beta)_k a^{\beta-1+\ell}/(\beta)_\ell$. Thus with $u=a^2/R^2$,
\[
 \begin{aligned}
 g^{(k)}(a)
 &=(\beta)_k a^{\beta-1}\mathcal M((1-u\|P\|_2^2)^M)\\
 &=(\beta)_k a^{\beta-1}\sum_{j=0}^M\binom Mj(1-u)^{M-j}u^j B_j\ \ge\ 0 .
 \end{aligned}
\]
All lower derivatives vanish at zero since $\beta>0$. Integrating $k$ times
shows that $g(a)/a^{k-1}$ is nondecreasing, since its integral kernel is
$(1-b/a)^{k-1}/(k-1)!$ for $0<b<a$.

Weight the gamma sample by
\begin{equation}\label{eq:truncated}
 \mathbf 1_{\{A<R\}}\left(1-\|X\|_2^2/R^2\right)_+^M .
\end{equation}
The marginal density of $A$ is proportional to $e^{-a}g(a)$ on $(0,R)$.
Its ratio to the unit-rate gamma density of shape $k$ conditioned below $R$
is nondecreasing. Hence its mean is at least that of the latter law, by
nonnegative covariance of increasing functions.

\paragraph{Lower estimate.}
For $Z$ Poisson of mean $R$, integration by parts gives the truncated gamma
mean $k-k\Pr(Z=k)/\Pr(Z\ge k)$. Markov's inequality applied to $(k/R)^Z$ gives
\[
 \Pr(Z\le k)\le e^{-R+k+k\log(R/k)}
 \le e^{-(R-k)^2/(2R)}< e^{-6}<1/400 .
\]
Indeed integrate $1-k/x\ge(x-k)/R$ on $[k,R]$ and use
$(R-k)^2-12R=4k+32\sqrt{k}-20>0$. Thus the mean under
\eqref{eq:truncated} exceeds $k-k/399$.

\paragraph{Upper estimate.}
First weight instead by $e^{-512\|X\|_2^2}$, which preserves independence
between pairs. So first consider one unweighted pair. Realize $U,W$ as half
the squares of two independent standard normals. Rotating by $45$ degrees gives independent
standard normals $Z_1,Z_2$ with $U-W=Z_1Z_2$ up to sign and
$U+W=(Z_1^2+Z_2^2)/2$.
By symmetry and integration in $Z_2$ the weighted mean of $U+W$ is
\[
 \frac{\displaystyle\int_0^\infty x^2 e^{-x^2/2}(x^2+1/1024)^{-1/2}\,dx}
      {\displaystyle\int_0^\infty e^{-x^2/2}(x^2+1/1024)^{-1/2}\,dx}
 <\frac{20}{81}.
\]
The numerator is bounded by $\int_0^\infty xe^{-x^2/2}dx=1$. On $[0,1]$
use $e^{-x^2/2}\ge1-x^2/2$ to bound the denominator contribution below by
$\operatorname{arsinh}(32)-1/4>\log64-1/4$. On $[1,3/2]$ and $[3/2,2]$
use the exponential at the right endpoint and
$\sqrt{x^2+1/1024}\le(1001/1000)x$. The denominator exceeds
\[
 6(0.69)-\tfrac14+
 \frac{1000}{1001}\big(0.32\cdot0.40+0.13\cdot0.28\big)>81/20.
\]
The decimals are rational lower bounds for $\log2$, $e^{-9/8}$,
$\log(3/2)$, $e^{-2}$ and $\log(4/3)$ respectively. For the logs take
the first three terms of $2\sum_{j\ge0}y^{2j+1}/(2j+1)$ at $y=(x-1)/(x+1)$.
For the negative exponentials take the degree-nine Taylor polynomial.
The degree-eighteen sum at $6$ is greater than $400$.

Replacing the Gaussian weight by \eqref{eq:truncated} can only decrease the
mean of $A$. Indeed condition on the independent magnitudes $q_i=|X_i|$
under the Gaussian weight. By \eqref{eq:bilateral}, given $q_i>0$ the excess
$r=U_i+W_i-q_i$ has density proportional to $e^{-r}/\sqrt{r(r+2q_i)}$.
For $q'>q>0$ the ratio of the densities is proportional to
$\sqrt{(r+2q)/(r+2q')}$, increasing in $r$. Thus the conditional mean of
$A$ is increasing in each $q_i$.

The ratio $e^{512v}(1-v/R^2)_+^M$ is nonincreasing in $v=\sum_i q_i^2$
since $M\ge512R^2$. Reweighting by it can only decrease the mean by
opposite monotonicity under a product law. This covariance inequality
follows by induction conditioning on one coordinate at a time, starting with
the identity $2\operatorname{Cov}(f(X),g(X))=
\mathbb E[(f(X)-f(X'))(g(X)-g(X'))]$ for independent copies.
Truncation to $A<R$ decreases the mean again. Hence the mean in
\eqref{eq:truncated} is less than
\[
 k-d/4+20d/81=k-d/324<k-k/399 ,
\]
since $k\le d$. The contradiction gives some $B_j<0$ by $j=M$, yielding
the upper bound in \eqref{eq:dimension}.

\pdfbookmark[1]{A note on process}{process}
\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and
other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude
Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the
other. The author designed and directed the research program. \par
The decision to circulate this note, and the judgment that the process behind it makes the results worth a referee's
time, are the author's; the mathematics itself awaits external verification. The results are offered as proof
candidates pending external review, and no claim in this note should be treated as established until that review has
occurred.

\paragraph{Reproducing the finite checks.}
The accompanying programs use Python~3.10 or later with assertions enabled,
a C++17 compiler and the Boost Multiprecision headers. From the source directory,
run \mbox{\texttt{python3 -B checks/run.py}} to reproduce the finite calculations
in Appendices~\ref{sec:directions}--\ref{sec:dimension}.
The reductions to those calculations require separate mathematical review.

\clearpage
\pdfbookmark[1]{References}{refs}

\end{document}